\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{longtable}
\usepackage{newunicodechar}
\usepackage{xcolor}

\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Gregory V. Chudnovsky, St\'ephane Fischler, Tanguy Rivoal},pdfsubject={Developed with Claude (Anthropic)}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainprop}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem*{inputA1}{Input (A1)}
\newtheorem*{inputA2}{Input (A2) {\rm (Theorem A of Fischler--Rivoal, in the case used)}}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\Q}{\mathbb{Q}}\newcommand{\Z}{\mathbb{Z}}\newcommand{\C}{\mathbb{C}}\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}\newcommand{\Dc}{\mathbb{D}}
\newcommand{\cP}{\mathcal{P}}\newcommand{\cD}{\mathcal{D}}\newcommand{\cA}{\mathcal{A}}
\newcommand{\cT}{\mathcal{T}}\newcommand{\cN}{\mathcal{N}}\newcommand{\cR}{\mathcal{R}}
\newcommand{\cF}{\mathcal{F}}\newcommand{\cQ}{\mathcal{Q}}\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}\newcommand{\cE}{\mathcal{E}}\newcommand{\fM}{\mathfrak{M}}
\newcommand{\fP}{\mathfrak{P}}\newcommand{\EG}{\mathfrak{E}}
\newcommand{\rk}{\mathrm{rk}}\newcommand{\ord}{\mathrm{ord}}\newcommand{\Span}{\mathrm{Span}}
\newcommand{\Ann}{\mathrm{Ann}}\newcommand{\ev}{\mathrm{ev}}\newcommand{\adj}{\mathrm{adj}}
\newcommand{\tr}{{}^t\!}
\newcommand{\lean}[1]{\texttt{#1}}
\newunicodechar{∀}{\ensuremath{\forall}}\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{→}{\ensuremath{\to}}\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∑}{\ensuremath{\Sigma}}\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{φ}{\ensuremath{\varphi}}\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{α}{\ensuremath{\alpha}}\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{↑}{\ensuremath{\uparrow}}\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{θ}{\ensuremath{\theta}}\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{χ}{\ensuremath{\chi}}\newunicodechar{↥}{\ensuremath{\uparrow}}
\newunicodechar{⁻}{\ensuremath{{}^{-}}}\newunicodechar{¹}{\ensuremath{{}^{1}}}
\newunicodechar{₀}{\ensuremath{{}_{0}}}\newunicodechar{∏}{\ensuremath{\Pi}}
\title{A sharp measure of linear independence for values of $E$-functions with rational coefficients}
\author{Gregory V. Chudnovsky\thanks{Developed with Claude (Anthropic), including mathematical exposition
and formalization. The formalization scope and the inputs taken from earlier work are stated in
\S\ref{sec:prelim}, \S\ref{sec:lean} and Appendix~\ref{app:inputs}.}
\and St\'ephane Fischler \and Tanguy Rivoal}
\date{November 29, 2026}
\begin{document}\sloppy
\maketitle

\begin{abstract}
Let $g_1,\dots,g_n$ be $E$-functions with rational Taylor coefficients such that $1,g_1(1),\dots,g_n(1)$
are linearly independent over $\Q$. We prove that for every $\varepsilon>0$ there is $c>0$ such that
$|h_0+h_1g_1(1)+\dots+h_ng_n(1)|\ge c\,H^{-n-\varepsilon}$ for all $(h_0,\dots,h_n)\in\Z^{n+1}\setminus\{0\}$,
where $H=\max_i|h_i|$. The exponent $n$ is best possible. Nothing is assumed about the differential
equations satisfied by the $g_i$: they may be only a part of a solution of a differential system, of
arbitrary rank and with arbitrary algebraic relations. The case $n=1$ is due to Fischler and Rivoal.
As consequences we obtain best possible measures for polynomials in values of $E$-functions with rational coefficients (so that
every transcendental value $g(1)$ is an $S$-number of type $1$ in Mahler's classification), and the
bound $\mu(\lambda)\le d(d+1)$ for the irrationality exponent of every irrational real number $\lambda$
of degree $d$ over the ring of values of $E$-functions with rational coefficients; in particular
$\mu(F(\alpha))\le d(d+1)$ for an $E$-function $F$ with rational coefficients and a real algebraic
number $\alpha$ of degree $d$ with $F(\alpha)$ irrational. The proof uses the multiplicity estimate of
Fischler and Rivoal and replaces their non-degeneracy argument by a passage to a sub-system of
maximal slope. The results are formally verified in Lean~4 with Mathlib, with two quoted results from
the theory of $E$-functions as explicit hypotheses.
\end{abstract}

\tableofcontents

\begin{center}\fbox{\begin{minipage}{0.94\textwidth}\small
\textbf{Status.} The results of this paper have been formalized in Lean~4 with Mathlib and checked
by the Lean kernel, with the two quoted results (A1) and (A2) of \S\ref{sec:prelim} as explicit
hypotheses (they are propositions, not Lean axioms):
Theorem~\ref{thm:main} is the theorem \lean{EFun.main\_goal} of the library \lean{ClaudeLean};
Theorem~\ref{thm:dep}, Proposition~\ref{prop:root} and Corollary~\ref{cor:P1} (Problem~1) are
\lean{EFun.measure\_dep}, \lean{EFun.root\_measure} and \lean{EFun.problem1\_sym\_main};
Corollaries~\ref{cor:poly} and \ref{cor:transc} (polynomials in the values) are
\lean{EFun.poly\_measure\_main}, \lean{EFun.pow\_measure\_main} and \lean{EFun.pow\_measure\_transc\_main}.
All of them depend only on the three standard axioms \lean{propext}, \lean{Classical.choice},
\lean{Quot.sound}. The development consists of 75 files, 14\,200 lines (\S\ref{sec:lean}).

\smallskip
What is \emph{not} formalized: the derivation of (A1) and (A2) from the literature (Andr\'e;
Beukers; Fischler--Rivoal); Corollary~\ref{cor:K} (coefficients in a number field); and the remarks
which are marked as such.

\smallskip
\emph{The proofs in this paper follow the Lean formalization statement by statement.} Each statement
carries the name of the Lean theorem which proves it.

\smallskip
\textbf{The two quoted results} are written out, in the precise form in which they are used and with
all definitions, in Appendix~\ref{app:inputs} (three pages), which can be read independently of the rest.
\end{minipage}}\end{center}

\section{Introduction}\label{sec:statements}

$E$-functions are a class of functions introduced by Siegel \cite{siegel} in 1929 to generalize arithmetic properties of the exponential function. They may have algebraic coefficients, but in the present paper all $E$-functions are assumed to have {\em rational} coefficients (unless explicitly stated otherwise). Accordingly, we will call 
\emph{$E$-function} any power series $g(z)=\sum_{k=0}^\infty a_k z^k/k!$ with rational coefficients $a_k$ such that the following properties hold:
\begin{itemize}\itemsep0pt
\item[(E1)] $g$ is holonomic: there are polynomials $p_0,\dots,p_{r-1}\in\Q[z]$, not all zero, with
$\sum_{i=0}^{r-1} p_i\,g^{(i)}=0$;
\item[(E2)] there is $C$ with $|a_k|\le C^{k+1}$ for all $k$;
\item[(E3)] there is $C$ such that for every $k$ the numbers $a_0,\dots,a_k$ have a common
denominator $\Delta_k$ with $1\le\Delta_k\le C^{k+1}$.
\end{itemize}
There exists a more general definition, but this is the one we shall use; in other words, $E$-functions are taken in the strict sense (\cite[Definition~1]{FR}). The precise definition of  $E$-functions used in the formalization is recalled in \S\ref{ssec:efun}. Examples of $E$-functions with rational coefficients are the polynomials in $\Q[z]$ and, more
interestingly, the hypergeometric series ${}_pF_q[a_1,\ldots,a_p;b_1,\ldots,b_q;\lambda z^{q-p+1}]$ with
$q\ge p\ge0$, $\lambda\in\Q$, $a_j\in\Q$ and $b_j\in\Q\setminus\Z_{\le0}$; for instance $e^z$ and the
Bessel function $J_0(z)=\sum_{k=0}^\infty(-1)^k(z/2)^{2k}/k!^2={}_0F_1[\,;1;-z^2/4]$. Not all
$E$-functions are polynomial expressions in hypergeometric ones, as shown by Fres\'an and
Jossen~\cite{FJ}.

Our main result is the following.

\begin{theorem}\label{thm:main}
Let $g_1,\dots,g_n\in\Q[[z]]$ be $E$-functions such that $1,g_1(1),\dots,g_n(1)$ are linearly independent
over $\Q$. Then for every $\varepsilon>0$ there is $c>0$ such that for all $(h_0,\dots,h_n)\in\Z^{n+1}\setminus\{0\}$,
with $H=\max(|h_0|,\ldots, |h_n|)$,
\[
\big|h_0+h_1g_1(1)+\dots+h_ng_n(1)\big|\ \ge\ c\,H^{-n-\varepsilon}.
\]
\end{theorem}

In this statement, the point $1$ may be replaced by any $r\in\Q^*$ (by using $g_i(rz)$ instead of $g_i$). The exponent $n$ is best possible
since Dirichlet's pigeonhole principle enables one to construct small linear combinations of $1$, $g_1(1)$, \ldots, $g_n(1)$. 

 Theorem \ref{thm:main} was announced in \cite{Ch}, and proved by Zudilin \cite{Zudilin2} under strong assumptions on the differential system satisfied by the $E$-functions $g_i$. 
The special case  $n=1$  is due to Fischler and Rivoal \cite[Theorem 1]{FR}, and it had been proved earlier by Zudilin \cite{Zudilin1} under an algebraic independence assumption on $g_1$ and its first derivatives; this assumption applies for instance to the Bessel function $J_0$. When $n$ is arbitrary but $(1,g_1,\dots,g_n)$ is itself a solution of a differential system whose components are linearly independent over $\C(z)$ and
$1$ is not a singularity, Theorem \ref{thm:main} reduces to Shidlovskii's linear independence measure \cite[p. 358, Theorem 1, Eq. (32)]{Shidlovskii}. The point in Theorem \ref{thm:main} is that the $g_i$ may be only a \emph{part} of a solution of a
differential system, of arbitrary rank and with arbitrary algebraic relations.

\smallskip\noindent\textbf{Formal status of Theorem~\ref{thm:main}.} Verified in Lean modulo (A1), (A2):
\begin{center}
\lean{EFun.main\_goal : SystemInput $\to$ MultiplicityInput $\to$ $\forall$ n, Measure n}.
\end{center}
The exact Lean statements are reproduced in \S\ref{sec:lean}.

\subsection*{Without the hypothesis of independence}
Theorem~\ref{thm:main} has the following formal consequence in which nothing is assumed about the values.

\begin{theorem}\label{thm:dep}
Let $g_1,\dots,g_m\in\Q[[z]]$ be $E$-functions and let $n+1$ be the dimension over $\Q$ of
$\Span_\Q\{1,g_1(1),\dots,g_m(1)\}$. Then for every $\varepsilon>0$ there is $c>0$ such that for all
$(h_0,\dots,h_m)\in\Z^{m+1}$ with $h_0+h_1g_1(1)+\dots+h_mg_m(1)\ne0$, and $H=\max(|h_0|,\ldots, |h_m|)$,
\[
\big|h_0+h_1g_1(1)+\dots+h_mg_m(1)\big|\ \ge\ c\,H^{-n-\varepsilon}.
\]
\end{theorem}

\subsection*{Irrationality measures}

Given a real irrational number $\lambda$, its {\em irrationality exponent} $\mu(\lambda)$ is the infimum of the set of all positive real numbers $\mu$ such that there is $C>0$ with the property that $|\lambda-p/q|\ge C\, q^{-\mu}$ for all
$p\in\Z$ and all integers $q\ge1$. Dirichlet's pigeonhole principle and continued fractions both provide infinitely many approximations $p/q$ such that $|\lambda-p/q|\le  q^{-2}$, so that $\mu(\lambda)\geq 2$. Equality holds for instance if the irrational number $\lambda$ is an algebraic number (this is Roth's theorem \cite{roth}), $\pi$ \cite{OAI}, the logarithm of a positive rational number \cite{LJZ,L}, or (using the case $n=1$ of Theorem~\ref{thm:main}) the value at a rational point of an $E$-function with rational Taylor coefficients \cite{FR}. 

\medskip

We shall deduce from Theorem \ref{thm:main} the following upper bound on the irrationality exponent of a number $\lambda$ integral  over the ring of values of $E$-functions.

\begin{mainprop}\label{prop:root}
Let $d\ge1$, let $E_0,\dots,E_{d-1}\in\Q[[z]]$ be $E$-functions, and let $\lambda$ be an irrational real
root of the polynomial
\[
\chi(X)=X^d+E_{d-1}(1)X^{d-1}+\dots+E_1(1)X+E_0(1).
\]
Then $\mu(\lambda)\le d\cdot n_1\le d(d+1)$, where
$n_1=\dim_\Q\Span_\Q\{1,E_0(1),\dots,E_{d-1}(1)\}$.
\end{mainprop}

The $E$-functions with rational coefficients form a ring (Proposition~\ref{prop:ring}), so their values
at~$1$ form a subring  of $\R$ denoted (as in \cite{FR0}) by $\mathbf E_{\mathbb Q}$. Proposition~\ref{prop:root} says that \emph{every irrational
real number which is integral of degree $d$ over $\mathbf E_{\mathbb Q}$ has irrationality exponent at most
$d(d+1)$}. The values of $E$-functions at algebraic points are of this kind:

\begin{corollary}[Problem 1 of \cite{Exp}]\label{cor:P1}
Let $F\in\Q[[z]]$ be an $E$-function and $\alpha\neq0$ a real algebraic number of degree $d$, with
conjugates $\alpha_1=\alpha,\alpha_2,\dots,\alpha_d\in\C$, such that $F(\alpha)$ is irrational. Let
\[
n_1(F,\alpha)=\dim_\Q\Span_\Q\big\{e_k\big(F(\alpha_1),\dots,F(\alpha_d)\big)\ :\ 0\le k\le d\big\}\ \le\ d+1,
\]
where the $e_k$ are the elementary symmetric functions, with $e_0=1$. Then
\[
\mu\big(F(\alpha)\big)\ \le\ d\cdot n_1(F,\alpha)\ \le\ d(d+1).
\]
\end{corollary}

It is important to notice that in Corollary \ref{cor:P1}, no hypothesis on the singularities of the minimal differential equation satisfied by $F$ is needed. The numbers $e_k(F(\alpha_1),\dots,F(\alpha_d))$ are real: up to sign they are the coefficients of the
characteristic polynomial of a real matrix (Lemma~\ref{lem:conj}).

\begin{remark}[the functions $G_k$; not formalized]\label{rem:Gk}
Put $G_k(z)=e_k(F(\alpha_1z),\dots,F(\alpha_dz))$, $0\le k\le d$. These are $E$-functions with
rational coefficients and $G_k(1)=e_k(F(\alpha_1),\dots,F(\alpha_d))$ (Remark~\ref{rem:Gkproof}).
Since the evaluation at $1$ maps $\Span_\Q\{G_0,\dots,G_d\}$ onto $\Span_\Q\{G_0(1),\dots,G_d(1)\}$,
\[
n_1(F,\alpha)\ \le\ n(F,\alpha):=\dim_\Q\Span_\Q\{G_0,\dots,G_d\},
\qquad\text{hence}\qquad \mu\big(F(\alpha)\big)\le d\cdot n(F,\alpha).
\]
For $F=\exp$, this is the bound $\mu(e^\alpha)\le d\cdot n(\alpha)$ in the paper \cite{Exp}, which improves on Kappe's classical upper bound $\mu(e^{\alpha})\le 4d^2-2d$ in \cite{kappe}.
\end{remark}

The following corollary of Proposition \ref{prop:root} is the only statement in this paper where $E$-functions with possibly non-rational coefficients appear.

\begin{corollary}\label{cor:K}
Let $\mathbb{K}$ be a number field, $F\in \mathbb{K}[[z]]$ an $E$-function, $\alpha\in\overline{\Q}^*$,
$\delta=[\mathbb{K}(\alpha):\Q]$. If $F(\alpha)$ is real and irrational, then $\mu(F(\alpha))\le\delta(\delta+1)$.
\end{corollary}

For comparison, the previously known bound in this generality was exponential in the degree:
$\delta(m+1)^\delta$, where $m+1$ is the size of a differential system satisfied by a vector of
$E$-functions containing $1$ and $F$ (\cite[Theorem~1]{FR0}); for instance $\delta\,2^\delta$ for
$e^\alpha$ and $\delta\,3^\delta$ for $J_0(\alpha)$ \cite[Corollary~2]{FR0}, against $\delta(\delta+1)$ here.

\subsection*{Polynomials in the values}
Since the $E$-functions form a ring, Theorem~\ref{thm:dep} applies to the monomials in given
$E$-functions. For $\underline t=(t_1,\dots,t_m)\in\N^m$ and $\underline \theta=(\theta_1,\dots,\theta_m)\in\R^m$ we write
$\underline \theta^{\underline t}=\theta_1^{t_1}\cdots\theta_m^{t_m}$ and $|\underline t|=t_1+\dots+t_m$. For a polynomial $P$ with integer
coefficients, $H(P)$ is the maximum of the absolute values of the coefficients of $P$.

\begin{corollary}\label{cor:poly}
Let $g_1,\dots,g_m\in\Q[[z]]$ be $E$-functions, $\theta_i=g_i(1)$, let $d\ge0$, and let
\[
D=\dim_\Q\Span_\Q\big\{\underline \theta^{\underline t}\ :\ \underline t\in\N^m,\ |\underline t|\le d\big\}.
\]
Then for every $\varepsilon>0$ there is $\kappa>0$ such that
\[
\big|P(\theta_1,\dots,\theta_m)\big|\ \ge\ \kappa\,H(P)^{-(D-1)-\varepsilon}
\]
for all $P\in\Z[x_1,\dots,x_m]$ of total degree at most $d$ with $P(\theta_1,\dots,\theta_m)\ne0$.
\end{corollary}

An important feature of Corollary \ref{cor:poly} is that nothing is assumed about the functions or about their values: algebraic relations between the
$\theta_i$ only make $D$ smaller. One has $1\le D\le\binom{m+d}{d}$, the number of the monomials of
degree at most $d$.

The special case $m=1$ of Corollary~\ref{cor:poly} reads as follows.

\begin{corollary}\label{cor:transc}
Let $g\in\Q[[z]]$ be an $E$-function, $\theta=g(1)$, and $d\ge0$.
\begin{itemize}\itemsep0pt
\item[\rm(i)] Let $D=\dim_\Q\Span_\Q\{1,\theta,\dots,\theta^d\}$. For every $\varepsilon>0$ there is
$\kappa>0$ such that $|P(\theta)|\ge\kappa\,H(P)^{-(D-1)-\varepsilon}$ for all $P\in\Z[x]$ of degree at
most $d$ with $P(\theta)\ne0$.
\item[\rm(ii)] If $\theta$ is transcendental, then for every $\varepsilon>0$ there is $\kappa>0$ such
that $|P(\theta)|\ge\kappa\,H(P)^{-d-\varepsilon}$ for all $P\in\Z[x]$ of degree at most $d$ with
$P(\theta)\ne0$, that is, with $P\ne0$.
\end{itemize}
\end{corollary}

In (i) one has $1\le D\le d+1$, and $D=d+1$ if $1,\theta,\dots,\theta^d$ are linearly independent over
$\Q$. In fact $\theta$ is the value at $1$ of an $E$-function with rational coefficients, so by
\cite[Proposition~2]{gvalues} (due to the referee of that paper; see also \cite{FR0} for a more
general statement) it is either rational ($D=1$) or transcendental ($D=d+1$), and (i) adds to (ii)
only the trivial rational case. We keep (i) because it is the statement verified in Lean, which does not
use this fact. For $d=1$ and $\theta$ irrational, (i) is the irrationality measure $\mu(\theta)\le2$ of \cite{FR}.

\begin{remark}[Best possible exponents; Mahler's classification]\label{rem:mahler}
\emph{(a) The exponents $D-1$ of Corollaries~\ref{cor:poly} and \ref{cor:transc} are best possible}
(as is the exponent $n$ of Theorem~\ref{thm:main}). Indeed, in Corollary~\ref{cor:poly} we may choose monomials whose values
$\omega_1,\dots,\omega_D$ form a basis of the span. By Dirichlet's pigeonhole principle, for every integer
$H\ge1$ there are integers $a_1,\dots,a_D$, not all zero, with $|a_j|\le H$ and
$|\sum_ja_j\omega_j|\le(\sum_j|\omega_j|)\,H^{-(D-1)}$; this number is not zero, and it is the value at
$\theta$ of a polynomial of degree at most $d$ and of height at most $H$.

\emph{(b) Mahler's classification.} For a real number $\theta$ let $w_d(\theta)$ be the supremum of the
real numbers $w$ such that $0<|P(\theta)|\le H(P)^{-w}$ for infinitely many $P\in\Z[x]$ of degree at
most $d$ (see \cite{Bu}). By $(a)$ and Corollary~\ref{cor:transc}, $w_d(\theta)=D-1$ for $\theta=g(1)$.
In particular, \emph{if $g(1)$ is transcendental then $w_d(g(1))=d$ for every $d\ge1$}: the number
$g(1)$ is an $S$-number of type $1$, as almost all real numbers are; and then also $w_d^*(g(1))=d$ for
the exponents of approximation by algebraic numbers of degree at most $d$, by Wirsing's inequality
$w_d^*\ge w_d/(w_d-d+1)$ \cite{Wi} (see also \cite{Bu}).

\emph{(c) Other points.} As in Theorem~\ref{thm:main}, the point $1$ may be replaced by rational points,
a different one for each function (use $g_i(r_iz)$, $r_i\in\Q^*$); for instance
Corollary~\ref{cor:poly} applies to polynomials in the values of one $E$-function at several rational
points. The linear independence over $\Q$ needed in Theorem~\ref{thm:main} can, for instance, be provided by
Delaygue's theorem on $E$-functions \cite{De}.

\emph{(d) The classical case.} If $g_1,\dots,g_m$ are algebraically independent over $\C(z)$ and form,
with $1$, a solution of a system of linear differential equations for which $1$ is not a singularity,
then $D=\binom{m+d}{d}$, and the estimate of Corollary~\ref{cor:poly} follows from the classical measure
quoted after Theorem~\ref{thm:main}, applied to the monomials. As for Theorem~\ref{thm:main}, the new
feature is that no such hypothesis is made. For the classical algebraic independence measures of
Lang and Galochkin see \cite[Theorem~5.12 and the remarks after it]{FN}; Adamczewski and Faverjon
\cite[Corollary~1.2]{AF} have recently extended the Siegel--Lang measure to every algebraically
independent family of values of $E$-functions at algebraic points, without the hypothesis on the
differential system. Here no hypothesis of algebraic independence is made, and the exponent is best
possible.
\end{remark}

\smallskip\noindent\textbf{Formal status.} Theorem~\ref{thm:dep}, Proposition~\ref{prop:root} and
Corollary~\ref{cor:P1} are verified in Lean modulo (A1), (A2): they are the theorems
\lean{EFun.measure\_dep}, \lean{EFun.root\_measure} and \lean{EFun.problem1\_sym\_main}
(\lean{EFun.problem1\_main} is the form with the exponent $d(d+1)$). They are proved in
\S\ref{sec:alg}; the exact Lean statements are reproduced in \S\ref{sec:lean}.
Corollary~\ref{cor:K} and Remark~\ref{rem:Gk} are not formalized; Corollary~\ref{cor:K} is deduced
from Proposition~\ref{prop:root} in Remark~\ref{rem:Gkproof}, using a classical fact on $E$-functions
over number fields.
Corollaries~\ref{cor:poly} and \ref{cor:transc} are verified in Lean modulo (A1), (A2): they are the
theorems \lean{EFun.poly\_measure\_main}, and \lean{EFun.pow\_measure\_main},
\lean{EFun.pow\_measure\_transc\_main}; they are proved in \S\ref{sec:poly}. The inequality
$D\le\binom{m+d}{d}$ is not formalized.

\subsection*{The idea, and the plan of the proof}
Fischler and Rivoal prove that their differential system is non-degenerate (no sub-system has too
 large a ``slope''), which is the hard part of \cite{FR} (see \cite[\S 3.3 and \S 5]{FR}). Here nothing of the kind is proved. One
embeds the numbers $1,g_1(1),\dots,g_n(1)$ in a large system (polynomials of degree $D$ in auxiliary
variables, \S\ref{sec:constr}), takes the quotient by the ``orbit module'' $\cT$ (which replaces every
hypothesis of algebraic independence; functional relations play a central role also in the recent
approach of Adamczewski and Faverjon \cite{AF} to the Siegel--Shidlovskii method), and \emph{passes to} a sub-quotient $\cN^*/\cT$ of maximal
slope. The auxiliary polynomial is constructed inside $\cN^*$ (\S\ref{sec:aux}); the multiplicity
estimate of Fischler--Rivoal applied to the system on $\cN^*/\cT$ shows that its derivatives at $z=1$
fill $\cN^*/\cT$ (\S\ref{sec:frame}); and the only thing to be shown about $\cN^*$ --- that the final
linear forms in $1,g_1(1),\dots,g_n(1)$ fill $\Q^{n+1}$ --- follows from the smallness of these forms
themselves (\S\ref{sec:arith}, \S\ref{sec:end}). The linear independence of $1,g_1(1),\dots,g_n(1)$
over $\Q$ is used twice: in Lemma~\ref{lem:ok} and in Lemma~\ref{lem:transfer}.

The abstract part of the argument (slopes, the system on a sub-quotient, the zero estimate) is
isolated in \S\ref{sec:frame} under the name of a \emph{zero-estimate datum}; it does not mention $E$-functions.
The same abstract zero estimate should apply to other constructions in which a multiplicity estimate
of the type (A2) is available.

The deduction of the irrationality measures (\S\ref{sec:alg}) uses neither the conjugates of $\alpha$
nor Galois theory. For a number field $\mathbb K$ of degree $d$ over $\Q$ containing $\alpha$, let $C\in M_d(\Q)$ be the
matrix of the multiplication by $\alpha$ in a basis of $\mathbb K$. The entries of the matrix
$U(z)=F(zC)=\sum_NF_NC^Nz^N$ are $E$-functions with rational coefficients, and $F(\alpha)$ is an
eigenvalue of the real matrix $U(1)$. So $F(\alpha)$ is a root of the characteristic polynomial $\chi$
of $U(1)$, whose coefficients are values at $1$ of $E$-functions; the number $q^d\chi(p/q)$ is an
integer linear form in these values, it is small when $p/q$ is close to $F(\alpha)$, and it vanishes
for finitely many $p/q$ only. The conjugates appear only at the end, to identify the coefficients of
$\chi$ with the elementary symmetric functions of the numbers $F(\alpha_j)$.

\subsection*{Graded Pad\'e approximations}
The construction of \S\ref{sec:constr} is that of the graded Pad\'e approximations of \cite{Ch}.
There, polynomials $P_i(x\,|\,\bar c)$ in groups of auxiliary variables $\bar c_i=(c_{i,1},\dots,c_{i,k_i})$,
homogeneous in each group, are chosen so that the remainder
$\sum_iP_i(x\,|\,\bar c)\sum_jc_{i,j}f_i^{(j)}(x)$ vanishes at $x=0$ to a high order for every $\bar c$;
the auxiliary variables are then replaced by solutions of the adjoint systems (symmetric products), and
new approximations are obtained by differentiation \cite[Lemma~1.1]{Ch}. Here the auxiliary variables
are the $t^{(i)}$, the substitution is $t=\rho\phi(z)$ of Lemma~\ref{lem:flow}, the remainder is the form
$P_0+\sum_iP_i\,(t^{(i)}\cdot f)$, and the polynomials are found by Siegel's lemma as in
\cite[Theorem~2.1]{Ch}. The difference lies in the non-degeneracy. In \cite[Theorem~1.1]{Ch} it is
stated for the whole system: the derivatives of the approximations have full rank at every
non-singular point; a complete proof is given there for systems that are normal in the sense of
Siegel \cite[Theorem~1.2, Corollary~1.1]{Ch}. Here no such statement is proved for the whole system:
the orbit module $\cT$ absorbs the relations that make the system non-normal; the auxiliary
polynomial is taken in the sub-quotient $\cN^*/\cT$ of maximal slope, where the multiplicity estimate
of Fischler and Rivoal gives the zero estimate; and the full rank of the final linear forms is
obtained arithmetically, from their smallness and the linear independence of $1,g_1(1),\dots,g_n(1)$
over $\Q$. This is why Theorem~\ref{thm:main} assumes this independence. For further discussions and applications of graded Pad\'e approximations, we refer to \cite{FR, Zudilin1, Zudilin2, Zudilin3}.

\subsection*{Declaration of AI use and contributions of the authors}
 The proofs
use, as a quoted input, the multiplicity estimate of Fischler and Rivoal, Theorem~A of \cite{FR} (from \cite{FR2}), as
input (A2) of \S\ref{sec:prelim}; input (A1) rests on Andr\'e's \cite{An} and Beukers' \cite{Be} theory of $E$-functions in
the form given by Fischler and Rivoal \cite{FR}. The two inputs, and what has to be trusted besides the Lean
verification, are stated in Appendix~\ref{app:inputs}. 

\bigskip

The investigation, proof development, formalization, and exposition were
carried out by Gregory V. Chudnovsky with Claude (Anthropic). St\'ephane Fischler and Tanguy Rivoal
worked on the exposition and on the consistency with previously published results. The human authors
are responsible for the present manuscript.

\section{The setting and the two quoted results}\label{sec:prelim}

\subsection{$E$-functions and their values}\label{ssec:efun}
$E$-functions were defined in \S\ref{sec:statements}; here we fix the notation of the formalization.
For $g=\sum_{k\ge0}g_kz^k\in\Q[[z]]$ put $a_k(g)=k!\,g_k$, so that $g=\sum_ka_k(g)z^k/k!$. Thus $g$
is an $E$-function~if
\begin{itemize}\itemsep0pt
\item[(E1)] $g$ is holonomic: there are polynomials $p_0,\dots,p_{r-1}\in\Q[z]$, not all zero, with
$\sum_ip_i\,g^{(i)}=0$;
\item[(E2)] there is $C$ with $|a_k(g)|\le C^{k+1}$ for all $k$;
\item[(E3)] there is $C$ such that for every $k$ the numbers $a_0(g),\dots,a_k(g)$ have a common
denominator $\Delta_k$ with $1\le\Delta_k\le C^{k+1}$.
\end{itemize}
By (E2) the series converges for every $z\in\C$; we write $g(z)$ for its sum, and $g(1)\in\R$ for the
value at $1$ (\lean{IsEFunction}, \lean{val1}, \lean{efun}). The class $\EG$ of the series satisfying
(E2) and (E3) only (\lean{EG}) is closed under sums, rational multiples and multiplication by
polynomials (\lean{EG.add}, \lean{EG.smul}, \lean{EG.poly\_mul}); it is all that the construction
of \S\ref{sec:aux} needs.

\subsection{The disc and the Nilsson class}
All functions of this paper live on the disc
\[
\Dc=\{z\in\C:\ |z-1|<1\}.
\]
It contains the point $1$, where the values and the arithmetic are, and it touches the point $0$,
where the orders of vanishing are measured: near $0$ it contains every sector $|\arg(z)|\le a<\pi/2$.
No continuation outside $\Dc$ is ever used; identities between analytic functions are proved near
$z=1$, or at $z=1$ together with a differential equation, and transported to $\Dc$.

\begin{definition}[\lean{NilssonGE}]\label{def:nilsson}
Let $g:\C\to\C$ and $\kappa\in\R$. We say that $g$ is \emph{in the Nilsson class at $0$, of order at
least $\kappa$}, if there are finitely many terms $z^{e_i}(\log z)^{j_i}h_i(z)$ ($e_i\in\C$,
$j_i\in\N$, $h_i$ analytic at $0$, principal branches) with $\mathrm{Re}(e_i)\ge\kappa$ and $r>0$
such that $g(z)=\sum_iz^{e_i}(\log z)^{j_i}h_i(z)$ for all $z\in\Dc$ with $|z|<r$.
\end{definition}

Only lower bounds for orders are used. The class is closed under sums and products, the orders
adding up (\lean{NilssonGE.add}, \lean{NilssonGE.mul}); a function analytic at $0$ has order $\ge0$,
and $z^Kh(z)$ with $h$ analytic at $0$ has order $\ge K$.

\subsection{Differential systems on the disc}\label{ssec:systems}
Let $q\ge0$, $A_0\in M_q(\C[z])$ and $i_0\ge0$. A \emph{solution on $\Dc$} of
\begin{equation}\label{eq:sys}
Y'=z^{-i_0}A_0(z)\,Y
\end{equation}
is a function $Y:\C\to\C^q$ whose coordinates are differentiable at every point of $\Dc$, with the
derivative given by \eqref{eq:sys} (\lean{SolvesOn}). A solution on $\Dc$ which vanishes at $1$
vanishes on $\Dc$ (Gronwall's inequality along the segment from $1$ to $z$; \lean{solvesOn\_eq\_zero}
in \lean{EFUnique}). The system is \emph{regular at $0$} if every coordinate of every solution on
$\Dc$ is in the Nilsson class at $0$ (\lean{RegularAtZero}).

For $P=(P_1,\dots,P_q)\in\C[z]^q$ the \emph{remainder} of a solution $Y$ is $R(P,Y)(z)=\sum_iP_i(z)Y_i(z)$
(\lean{remainder}). Put
\[
\Delta_0P=z^{i_0}P'+\tr A_0P,\qquad\text{so that}\qquad R(P,Y)'=z^{-i_0}R(\Delta_0P,Y)\ \text{ on }\Dc
\]
(\lean{hasDerivAt\_remainder}). The higher derivatives are governed by the recursion
\begin{equation}\label{eq:iter}
P^{[0]}=P,\qquad P^{[k+1]}=z^{i_0}\big(P^{[k]}\big)'-k\,i_0\,z^{i_0-1}P^{[k]}+\tr A_0\,P^{[k]}
\end{equation}
(\lean{iter}, \lean{iterStep}): one has $P^{[k]}=z^{ki_0}\big(\frac d{dz}+z^{-i_0}\tr A_0\big)^kP$, a
vector of polynomials, and
\begin{equation}\label{eq:iterder}
R(P,Y)^{(k)}(z)=z^{-ki_0}R\big(P^{[k]},Y\big)(z)\quad(z\in\Dc),\qquad
R(P,Y)^{(k)}(1)=\sum_iP^{[k]}_i(1)\,Y_i(1)
\end{equation}
(\lean{iteratedDeriv\_remainder}, \lean{iteratedDeriv\_remainder\_one}). Finally let $\varrho(P)$
be the dimension of the space of the initial values $Y(1)$ of the solutions $Y$ on $\Dc$ with
$R(P,Y)\equiv0$ on $\Dc$ (\lean{rho}).

\subsection{The first quoted result: the system}

\begin{inputA1}[\lean{SystemInput}]
Let $g_1,\dots,g_n\in\Q[[z]]$ be $E$-functions such that $1,g_1(1),\dots,g_n(1)$ are linearly
independent over $\Q$. Then there are $m\ge0$, $E$-functions $f_0,\dots,f_m\in\Q[[z]]$, an integer
$i_0\ge0$, a matrix $S_0\in M_{m+1}(\Q[z])$, rational numbers $c_{i,\ell}$ $(1\le i\le n,\ 0\le \ell\le m)$
and a function $\phi:\C\to M_{m+1}(\C)$ such that, with $f=\tr(f_0,\dots,f_m)$:
\begin{itemize}\itemsep0pt
\item[(i)] $z^{i_0}f'=S_0f$ (an identity of power series);
\item[(ii)] $g_i(1)=\sum_\ell c_{i,\ell}f_\ell(1)$ for $1\le i\le n$;
\item[(iii)] $\phi(1)=I$, and at every point $z$ of $\Dc$ the entries of $\phi$ are differentiable with
$\phi'(z)=-\phi(z)\,z^{-i_0}S_0(z)$;
\item[(iv)] every entry of $\phi$ is in the Nilsson class at $0$;
\item[(v)] $f_0=1$ and $f_0,\dots,f_m$ are linearly independent over $\C[z]$.
\end{itemize}
\end{inputA1}

\noindent\emph{Where it comes from (not formalized).} The statement combines the construction of
a differential system containing $1,g_1,\dots,g_n$ with the existence of the inverse fundamental
matrix. Let $\mathcal V$ be the
$\Q(z)$-span of $1$ and all the derivatives $g_i^{(k)}$; it is finite dimensional and stable under
$d/dz$. A basis $w$ of $\mathcal V$ made of $1,g_1,\dots,g_n$ and derivatives of the $g_i$ satisfies
$w'=S_1w$ with $S_1\in M_{m+1}(\Q(z))$. By Andr\'e \cite{An}, $0$ is at worst a regular singularity of
the minimal operator of each $g_i$, and regularity passes to direct sums, quotients and duals of
differential modules \cite[\S3.1]{PS}; so $0$ is at worst a regular singularity of $Y'=S_1Y$. Then
\cite[Proposition~2]{FR} (Beukers' desingularization over $\Q$, preserving the function $1$ and the
regular singularity at $0$) gives $E$-functions $f$ with $f'=Sf$, $S\in M_{m+1}(\Q[z,1/z])$, with (v),
and polynomials $Q_{j,\ell}\in\Q[z]$ with $w_j=\sum_\ell Q_{j,\ell}f_\ell$; put $c_{i,\ell}=Q_{i,\ell}(1)$, and
$S_0=z^{i_0}S$ with $i_0$ large. Finally let $U$ be the fundamental matrix of $Y'=SY$ on $\Dc$ with
$U(1)=I$ (it exists because $\Dc$ is simply connected and does not contain $0$) and $\phi=U^{-1}$;
then $\phi'=-\phi S$, and the entries of $\phi$ are in the Nilsson class at $0$ because $0$ is at
worst a regular singularity of $Y'=SY$ and of its adjoint.

\begin{remark}[two items of (A1) are not used]\label{rem:A1}
The formalization shows that item (v) is never used: neither $f_0=1$ nor the linear independence of
the $f_\ell$ over $\C(z)$ enters the verified proof (the corresponding fields \lean{hf0}, \lean{hfind}
of the structure \lean{SData} are carried along and never read). The independence would be
needed to treat vectors $P$ with complex coefficients in Lemma~\ref{lem:ok} below; the proof only
needs that lemma for $P$ with rational coefficients, where it follows from the fibre lemma.

This is a remark about the proof only: the theorem as verified assumes the full statement (A1),
which follows from the literature as explained above.
\end{remark}

\subsection{The second quoted result: the multiplicity estimate}

\begin{inputA2}[\lean{MultiplicityInput}]
Let $q\ge0$, $A_0\in M_q(\C[z])$, $i_0\ge0$ be such that the system \eqref{eq:sys} is regular at $0$.
Then there is an integer $c_1\ge0$, depending only on $(q,A_0,i_0)$, with the following property. Let
$N\ge0$, $P\in\C[z]^q$ with $\deg P_i\le N$, let $Y_1,\dots,Y_J$ be solutions of \eqref{eq:sys} on
$\Dc$ and $\kappa_1,\dots,\kappa_J\in\R$ such that the remainders $R(P,Y_j)$ are linearly independent
over $\C$ as functions on $\Dc$ and $R(P,Y_j)$ is in the Nilsson class at $0$ of order at least
$\kappa_j$. Let $\tau\in\Z$ be such that
\[
(N+1)\big(q-\varrho(P)\big)-\tau\ \le\ \sum_{j=1}^J\kappa_j .
\]
Then \emph{(i)} $\tau\ge-c_1$; \emph{(ii)} if $0\le\tau\le N-c_1$, then for every $\alpha\in\C^*$ the
matrix $\big(P^{[k]}_i(\alpha)\big)_{0\le k<\tau+c_1-1,\ 1\le i\le q}$ has rank at least $q-\varrho(P)$.
\end{inputA2}

\noindent Input (A2) is \cite[Theorem~A]{FR} (stated there in \S3.1), specialized to systems
$Y'=z^{-i_0}A_0Y$ with $A_0$ polynomial and read on the disc $\Dc$. A self-contained statement, the
text of \cite[Theorem~A]{FR} and a point-by-point comparison are in Appendix~\ref{app:inputs}; the
reader who wants to check the input should go there. Here is the comparison with the original source
of that theorem.

\smallskip\noindent\emph{Comparison with the original source} (\cite[\S5.2, Theorem~3 and the statement preceding
it]{FR2}, arXiv:1811.08758). There the vanishing conditions are at a finite set
$\Sigma\subset\C\cup\{\infty\}$, the solutions with zero remainder are a family $(Y_j)_{j\in J}$,
$\varrho=\mathrm{Card}\,J$, assumed linearly independent and in the Nilsson class at the points of
$\Sigma$, the hypothesis is
$\sum_{\sigma\in\Sigma}\sum_{j\in J_\sigma}\ord_\sigma R(Y_j)\ge(N+1)(q-\mathrm{Card}\,J_\infty-\varrho)-\tau$,
and the conclusions are: $\tau\ge-c_1$; $\rk(P_{k,i}(z))=q-\varrho$ if $\tau\le N-c_1$; and the rank at
$\alpha$ is $\ge q-\varrho-\mathrm{Card}\,J_\alpha$ if moreover $\tau\ge0$, the $P_{k,i}$, $k<\tau+c_2$,
are holomorphic at $\alpha$, and $\alpha$ is an ordinary point (or a regular singularity with a
condition on the exponents); $c_1,c_2$ depend only on the system and $\Sigma$. Here
$P_{k,i}=\big((\frac d{dz}+\tr A)^{k-1}P\big)_i$, $k\ge1$. We use it with $\Sigma=\{0\}$ (so
$J_\infty=\emptyset$, and nothing is required at $\infty$, where our systems are irregular), with
$A=z^{-i_0}A_0$, whose only finite singularity is $0$, and with an ordinary point $\alpha\ne0$. In
the form above the rows are $P^{[k]}(\alpha)=\alpha^{ki_0}P_{k+1,\cdot}(\alpha)$, $0\le k<\tau+c_1-1$,
which have the same rank as the rows $P_{k,\cdot}(\alpha)$, $1\le k<\tau+c_1$; the solutions are
considered on $\Dc$ only, which contains a sector at $0$; and orders are replaced by real lower
bounds $\kappa_j$ for them. The hypothesis that the solutions at $0$ are in the Nilsson class is
written explicitly: as in \cite[\S5.1]{FR2}, the number $\varrho$ counts the solutions with zero
remainder which are in the Nilsson class at $0$, and under our hypothesis all solutions are (see
(D6) in Appendix~\ref{app:inputs}); the proof in the source uses at each point of $\Sigma$ a full basis of solutions with
generalized orders bounded below and a Wronskian of bounded order. The source in turn relies on
\cite[Theorem~3.1]{F18} and \cite{BB}.

\smallskip
Besides (A1) and (A2) the proof uses Siegel's lemma, which is in Mathlib
(\lean{Int.Matrix.exists\_ne\_zero\_int\_vec\_norm\_le}), and nothing else from outside.

\section{Pairings, zero-estimate data, and the abstract zero estimate}\label{sec:frame}

This section contains no $E$-functions. Everything ``rational'' is a module over the principal
ideal domain $\Q[z]$; there are no vector spaces over $\Q(z)$ and no ranks over $\Q(z)$. The numbers
which play the role of ranks are dimensions of complex vector spaces of \emph{pairings}.

\paragraph{Background.} 
The methods coming from Algebra used here are elementary. Over the principal ideal domain $\Q[z]$, submodules of finitely
generated modules are finitely generated, and finitely generated torsion-free modules are free
\cite[Chapter~III, \S7]{Lang}; this is used for the quotients $\cN/\cT$. A module $\fM$ with the map
$\delta$ plays the role of the differential module of a linear differential system \cite{PS}: for
$\fM=\Q[z]^q$ and $\delta=\Delta_0$ it is the module of polynomial vectors of the Siegel--Shidlovskii
method. A pairing plays the role of a solution: for a solution $Y$ of \eqref{eq:sys}, the pairing
$P\mapsto R(P,Y)$ is the remainder of the Siegel--Shidlovskii method \cite{Shidlovskii,FR}. The
annihilators of Lemma~\ref{lem:ann} are the stable submodules of polynomial vectors whose remainders
vanish on given solutions, as in the proofs of Shidlovskii's lemma and of multiplicity estimates
\cite{Shidlovskii,BB,FR2}. Ranks over $\Q(z)$ are replaced by the dimensions $r(\cN)$, $e(\cN)$ of
spaces of pairings (Definition~\ref{def:slopes}), and the passage to a submodule of maximal slope
$r/e$ replaces the non-degeneracy condition of \cite[\S3.3]{FR}. The Nilsson class and regular
singular points are as in \cite{PS}. All of this is formalized with the definitions given below; no
part of the Lean library beyond these definitions is needed to read the proof.

\subsection{Pairings}
Let $\fM$ be a module over $\Q[z]$, $\delta:\fM\to\fM$ a map, and $i_0\ge0$.

\begin{definition}[\lean{IsPairing}]\label{def:pairing}
A \emph{pairing} (for $\delta$, $i_0$) is a map $R$ from $\fM$ to the functions $\C\to\C$ such that
$R(a+b)=R(a)+R(b)$, $R(pa)(z)=p(z)R(a)(z)$ for $p\in\Q[z]$, and, for every $a\in\fM$ and $z\in\Dc$,
the function $R(a)$ is differentiable at $z$ with
\[
R(a)'(z)=z^{-i_0}\,R(\delta a)(z).
\]
\end{definition}

Pairings form a complex vector space (\lean{pairingSub}). Two examples: for a solution $Y$ on $\Dc$
of \eqref{eq:sys} with $A_0\in M_q(\Q[z])$, the map $P\mapsto R(P,Y)$ is a pairing on
$\fM=\Q[z]^q$ for $\delta=\Delta_0$ (\lean{isPairing\_remainder}); the second example is
Lemma~\ref{lem:flow}.

\begin{lemma}[fibre lemma; \lean{IsPairing.eq\_zero\_of\_fibre}]\label{lem:fibre}
Let $\cN\subset\fM$ be a finitely generated submodule with $\delta\cN\subset\cN$, and $R$ a pairing
such that $R(a)(1)=0$ for all $a\in\cN$. Then $R(a)(z)=0$ for all $a\in\cN$ and $z\in\Dc$.
\end{lemma}
\begin{proof}
Let $Q_1,\dots,Q_s$ generate $\cN$ and write $\delta Q_a=\sum_bb_{ab}Q_b$ with $b_{ab}\in\Q[z]$. The
vector $y=(R(Q_a))_a$ is a solution on $\Dc$ of $y'=z^{-i_0}(b_{ab}(z))\,y$ with $y(1)=0$, so $y=0$ on
$\Dc$ by uniqueness; and $R(\sum p_aQ_a)=\sum p_a\,y_a$.
\end{proof}

\begin{lemma}[annihilators; \lean{annSub}, \lean{annSub\_stable}, \lean{annSub\_saturated}]\label{lem:ann}
Let $W\subset\fM$ be a submodule with $\delta W\subset W$ and $\cQ$ a set of pairings. Then
\[
\Ann_W(\cQ)=\{a\in W:\ R(a)(z)=0\ \text{for all }R\in\cQ,\ z\in\Dc\}
\]
is a submodule of $W$, stable under $\delta$, and saturated in $W$: if $a\in W$, $p\in\Q[z]$, $p\ne0$
and $pa\in\Ann_W(\cQ)$, then $a\in\Ann_W(\cQ)$.
\end{lemma}
\begin{proof}
If $R(a)=0$ on the open set $\Dc$ then $R(\delta a)(z)=z^{i_0}R(a)'(z)=0$ there. If $p(z)R(a)(z)=0$ on
$\Dc$, then $R(a)$ vanishes on $\Dc$ outside the finitely many zeros of $p$, hence on $\Dc$ by
continuity.
\end{proof}

\subsection{Zero-estimate data, slopes, and the module $\cN^*$}

\begin{definition}[\lean{Frame}]\label{def:frame}
A \emph{zero-estimate datum} (briefly, a \emph{datum}; in the Lean files it is called a \emph{frame},
\lean{Frame}) consists of: $\fM$, $\delta$, $i_0$ as above; a family $(R_\iota)_{\iota\in I}$ of
pairings (the \emph{basic} pairings; the index set is arbitrary); elements $Q_1,\dots,Q_s\in\fM$ such
that $W:=\sum_a\Q[z]Q_a$ satisfies $\delta W\subset W$; a subset $\cQ_\cT$ of the complex span $\cP$ of
the basic pairings; and a complex vector space $\cF$ of maps from $\fM$ to the functions $\C\to\C$.
\end{definition}

For a datum we put (\lean{Frame.T}, \lean{Rsp}, \lean{evalGen}, \lean{Asp}, \lean{Fbar}):
\begin{align*}
\cT&=\Ann_W(\cQ_\cT), &
\cR(\cN)&=\{R\in\cP:\ R(a)(1)=0\ \ \forall a\in\cN\}\quad(\cN\subset\fM),\\
\ev(R)&=\big(R(Q_a)(1)\big)_{1\le a\le s}\in\C^s, &
\cA(\cN)&=\ev\big(\cR(\cN)\big)\subset\C^s,\qquad \overline\cF=\ev(\cF)\subset\C^s .
\end{align*}
Every element of $\cP$ is a pairing. For $\cN\subset W$ stable under $\delta$, an element of $\cP$ is
in $\cR(\cN)$ if and only if it vanishes on $\cN$ identically on $\Dc$ (Lemma~\ref{lem:fibre}; $\cN$
is finitely generated because $W$ is and $\Q[z]$ is noetherian). An element of $\cP$ with $\ev(R)=0$
vanishes at $1$ on $W$; hence, for $\cN\subset W$ and $R\in\cP$: $R\in\cR(\cN)$ if and only if
$\ev(R)\in\cA(\cN)$ (\lean{mem\_Rsp\_of\_evalGen\_mem}). So the finite-dimensional spaces $\cA(\cN)$
carry all the information about the spaces $\cR(\cN)$.

\begin{definition}[\lean{Frame.rN}, \lean{Frame.eN}, \lean{Frame.IsAdm}, \lean{Frame.Ok}]\label{def:slopes}
For a submodule $\cN$ of $\fM$,
\[
r(\cN)=\dim\cA(\cT)-\dim\cA(\cN),\qquad e(\cN)=\dim\overline\cF-\dim\big(\overline\cF\cap\cA(\cN)\big).
\]
A submodule $\cN$ is \emph{admissible} if $\cN=\Ann_W(\cQ)$ for some set $\cQ\subset\cR(\cT)$ and
$\cN\not\subset\cT$. The datum is \emph{good} if
\begin{itemize}\itemsep0pt
\item[(F1)] $\cF\subset\cR(\cT)$;
\item[(F2)] if $a\in W$ and $Y(a)=0$ on $\Dc$ for all $Y\in\cF$, then $a\in\cT$;
\item[(F3)] $W\not\subset\cT$.
\end{itemize}
\end{definition}

An admissible $\cN$ satisfies $\cT\subset\cN\subset W$, is stable under $\delta$ and saturated in $W$
(Lemma~\ref{lem:ann}); $\cT$ itself is saturated in $W$; and $W=\Ann_W(\emptyset)$ is admissible in a
good datum. For admissible $\cN$ the number $r(\cN)$ is the dimension of $\cR(\cT)/\cR(\cN)$ and, by
(F1), $e(\cN)$ is the dimension of $\cF/(\cF\cap\cR(\cN))$. In the situation of \S\ref{sec:constr}, $r(\cN)$
is the rank of $\cN/\cT$ over $\Q[z]$ (cf.\ Lemma~\ref{lem:quo}(b)); this is never needed in general.
The quotient $r(\cN)/e(\cN)$ is the \emph{slope} of $\cN$.

\begin{lemma}[\lean{Frame.one\_le\_eN}, \lean{Frame.exists\_Nstar}]\label{lem:Nstar}
In a good datum: \emph{(a)} $1\le e(\cN)\le s$ and $r(\cN)\le s$ for every admissible $\cN$.
\emph{(b)} There is an admissible $\cN^*$ such that for every admissible $\cN$
\[
r(\cN)\,e(\cN^*)\ \le\ r(\cN^*)\,e(\cN),\qquad\text{and}\quad r(\cN^*)\le r(\cN)\ \text{ in case of equality.}
\]
\end{lemma}
\begin{proof}
(a) Take $a\in\cN\setminus\cT$. By (F2) there is $Y\in\cF$ with $Y(a)\not\equiv0$ on $\Dc$. Then
$Y\notin\cR(\cN)$ (otherwise $Y$ would vanish on $\cN$ on $\Dc$), so $\ev(Y)\in\overline\cF$ is not in
$\cA(\cN)$. (b) The pairs $(r,e)$ take finitely many values (\lean{exists\_max\_slope\_min}).
\end{proof}

\subsection{The system on $\cN/\cT$}
Let $\cN$ be admissible in a good datum. The $\Q[z]$-module $\cN/\cT$ is finitely generated and
torsion-free, hence free (\lean{exists\_basis\_mod}): there are $C_1,\dots,C_r\in\cN$ such that every
$a\in\cN$ is congruent modulo $\cT$ to some $\sum_ip_iC_i$, $p_i\in\Q[z]$, and $\sum_ip_iC_i\in\cT$
only if $p=0$. Since $\delta\cN\subset\cN$ there is $B\in M_r(\Q[z])$ with
$\delta C_i-\sum_jB_{ij}C_j\in\cT$ (\lean{Frame.Quo}). For $R\in\cR(\cT)$ --- which vanishes on $\cT$ on
$\Dc$ --- the vector $y_R=(R(C_i))_{1\le i\le r}$ is a solution on $\Dc$ of
\begin{equation}\label{eq:quo}
y'=z^{-i_0}B(z)\,y ,
\end{equation}
and for $p\in\Q[z]^r$ and $P=\sum_ip_iC_i$ the function $R(P)=\sum_ip_i\,y_{R,i}$ is the remainder
$R(p,y_R)$ of \S\ref{ssec:systems} for the system \eqref{eq:quo} (\lean{Frame.Quo.solvesOn},
\lean{remainder\_sol}). We consider two conditions:
\begin{itemize}\itemsep0pt
\item[(D1)] for every $w\in\C^r$ there is $R\in\cR(\cT)$ with $R(C_i)(1)=w_i$ for all $i$;
\item[(Nil)] for every $R\in\cP$ and $a\in\fM$ the function $R(a)$ is in the Nilsson class at $0$.
\end{itemize}

\begin{lemma}[\lean{EFFrame3}, \lean{EFFrame4}]\label{lem:quo}
Assume \emph{(D1)} and \emph{(Nil)}.

\emph{(a)} Every solution of \eqref{eq:quo} on $\Dc$ is $y_R$ for some $R\in\cR(\cT)$, and the system
\eqref{eq:quo} is regular at $0$.

\emph{(b)} $r(\cN)=r$.

\emph{(c)} Let $p\in\Q[z]^r$, $p\ne0$, $P=\sum_ip_iC_i$, and
\[
\cQ_P=\{R\in\cR(\cT):\ R(P)=0\ \text{on }\Dc\},\qquad \cN_P=\Ann_W(\cQ_P).
\]
Then $\cN_P$ is admissible, $\cN_P\subset\cN$, $\cR(\cN_P)=\cQ_P$, and
$\ \varrho(p)+r(\cN_P)=r$, where $\varrho(p)$ is the number of \S\ref{ssec:systems} for the system
\eqref{eq:quo}.
\end{lemma}
\begin{proof}
(a) By (D1) there are $R_j\in\cR(\cT)$ with $R_j(C_i)(1)=\delta_{ij}$; a solution $y$ coincides with
$\sum_jy_j(1)\,y_{R_j}$ by uniqueness; (Nil) gives the Nilsson property.

(b) Write $C_i=\sum_ac_{ia}Q_a$ and let $L:\C^s\to\C^r$, $L(x)_i=\sum_ac_{ia}(1)x_a$, so that
$L(\ev R)_i=R(C_i)(1)$ for $R\in\cP$. By (D1), $L$ maps $\cA(\cT)$ onto $\C^r$. An element
$R\in\cR(\cT)$ with $R(C_i)(1)=0$ for all $i$ vanishes at $1$ on $\cN=\sum\Q[z]C_i+\cT$; so the kernel
of $L$ on $\cA(\cT)$ is $\cA(\cN)$, and $\dim\cA(\cT)=r+\dim\cA(\cN)$.

(c) $\cN=\Ann_W(\cQ)$ with $\cQ\subset\cR(\cT)$, and every element of $\cQ$ vanishes on $P\in\cN$; so
$\cQ\subset\cQ_P$ and $\cN_P\subset\cN$. Moreover $P\in\cN_P$ and $P\notin\cT$, so $\cN_P$ is
admissible. $\cQ_P\subset\cR(\cN_P)$ by definition; conversely an element of $\cR(\cN_P)$ vanishes on
$\Dc$ on the stable module $\cN_P\ni P$. By (a), the solutions of \eqref{eq:quo} with zero remainder
are the $y_R$, $R\in\cQ_P=\cR(\cN_P)$, and their initial values form $L(\cA(\cN_P))$. As in (b),
$\dim L(\cA(\cN_P))=\dim\cA(\cN_P)-\dim\cA(\cN)$, that is $\varrho(p)=r-r(\cN_P)$.
\end{proof}

Thus $\varrho(p)$ is computed \emph{exactly} by the linear algebra of the spaces $\cA(\cdot)$; no
``saturated $\delta$-stable closure of $P$'' has to be constructed, and no equality of modules
$\cN_P=\cN^*$ has to be proved.

\subsection{The zero estimate}

\begin{proposition}[\lean{Frame.Quo.zero\_estimate}]\label{prop:zero}
Assume \emph{(A2)}. Let $\cN^*$ be as in Lemma~\ref{lem:Nstar}\emph{(b)} for a good datum,
$C_1,\dots,C_r$ a basis of $\cN^*$ modulo $\cT$ with matrix $B$, and assume \emph{(D1)}, \emph{(Nil)};
put $e=e(\cN^*)$. There is an integer $c_1\ge0$ such that the following holds. Let $N\ge0$,
$p\in\Q[z]^r\setminus\{0\}$ with $\deg p_i\le N$, $P=\sum_ip_iC_i$, and let $\kappa\in\R$ be such that
$Y(P)$ is in the Nilsson class at $0$ of order at least $\kappa$ for every $Y\in\cF$, and
\begin{equation}\label{eq:kappa}
(N+1)(rs-1)+(c_1+1)\,e\,s\ \le\ e\,s\,\kappa .
\end{equation}
Then for every integer $\tau$ with $(N+1)r-\tau\le e\kappa$ and $0\le\tau\le N-c_1$, and every
$\alpha\in\C^*$, the matrix $\big(p^{[k]}_i(\alpha)\big)_{0\le k<\tau+c_1-1,\ 1\le i\le r}$ has rank
$r$, where $p^{[k]}$ is the recursion \eqref{eq:iter} for the system \eqref{eq:quo}.
\end{proposition}
\begin{proof}
Let $c_1$ be the constant of (A2) for the system \eqref{eq:quo}, which is regular at $0$
(Lemma~\ref{lem:quo}(a)). Put $\cN'=\cN_P$, $r'=r(\cN')$, $e'=e(\cN')\ge1$; by Lemma~\ref{lem:quo}(c),
$r-\varrho(p)=r'$. Choose $Y_1,\dots,Y_{e'}\in\cF$ whose images in $\overline\cF$ are linearly
independent modulo $\overline\cF\cap\cA(\cN')$. The functions $Y_j(P)$ are linearly independent on
$\Dc$: if $Y=\sum a_jY_j$ kills $P$ on $\Dc$ then $Y\in\cQ_P=\cR(\cN')$ (by (F1)), so
$\ev(Y)\in\overline\cF\cap\cA(\cN')$ and $a=0$ (\lean{exists\_indep\_remainders}). They are the
remainders of the solutions $y_{Y_j}$, of order at least $\kappa$.

\emph{Step 1.} Apply (A2)(i) with $J=e'$, $\kappa_j=\kappa$ and $\tau'=-c_1-1$: its hypothesis must
fail, that is
\[
e'\kappa\ <\ (N+1)\,r'+c_1+1 .
\]
Suppose $r'e<re'$, i.e.\ $r'e\le re'-1$. Multiplying the last inequality by $e$ and using
$1\le e'\le s$ in \eqref{eq:kappa} gives
\begin{align*}
ee'\kappa&<(N+1)(re'-1)+(c_1+1)e,\\
ee'\kappa&\ge(N+1)\Big(re'-\frac{e'}s\Big)+(c_1+1)ee'\ \ge\ (N+1)(re'-1)+(c_1+1)e,
\end{align*}
a contradiction (\lean{slope\_arith}). Hence $r'e\ge re'$. Since $\cN'$ is admissible, the choice of
$\cN^*$ gives $r'e\le re'$, so the slopes are equal, and then $r\le r'$ by the minimality of
$r(\cN^*)$. As $r'=r-\varrho(p)\le r$, we get $\varrho(p)=0$, $r'=r$ and $e'=e$.

\emph{Step 2.} Apply (A2)(ii) with the given $\tau$: the hypothesis is $(N+1)r-\tau\le e\kappa$, and
the conclusion is that the rank is at least $r-\varrho(p)=r$.
\end{proof}

Condition \eqref{eq:kappa} says that $\kappa/(N+1)$ is larger than $r/e-1/(es)$, up to bounded
terms: closer to the maximal slope than the distance between two distinct slopes.

\section{The construction}\label{sec:constr}

From now on $n\ge1$, the $E$-functions $g_1,\dots,g_n$ satisfy the hypothesis of
Theorem~\ref{thm:main}, and $m$, $f$, $i_0$, $S_0$, $c=(c_{i,\ell})$, $\phi$ are given by (A1). Put
\[
k=m+1,\qquad \xi=f(1)\in\C^{k},\qquad \theta_0=1,\qquad\theta_i=g_i(1)=\sum_{\ell}c_{i,\ell}\xi_{\ell}\quad(1\le i\le n).
\]
(\lean{CData}, \lean{SData}, \lean{exists\_sdata}; \lean{CData.θ}.) By (A1)(i),(iii) and uniqueness,
\begin{equation}\label{eq:phif}
\phi(z)\,f(z)=\xi\qquad(z\in\Dc)
\end{equation}
(\lean{phi\_mulVec\_fvec}): the derivative of $\phi f$ on $\Dc$ is $-\phi z^{-i_0}S_0f+\phi z^{-i_0}S_0f=0$.

\subsection{Polynomials in $t$, the operator $\cD_0$, and the basic pairings}
Let $t=(t^{(i)}_\ell)$, $1\le i\le n$, $0\le \ell\le m$, be $nk$ variables, $\fP=\Q[z][t]$, and let
$\fP_j\subset\fP$ be the $\Q[z]$-module of the polynomials homogeneous of degree $j$ in $t$. Let
\[
\cD_0=z^{i_0}\frac{\partial}{\partial z}-\sum_{i=1}^n\sum_{\ell,j=0}^m(S_0)_{\ell,j}(z)\,t^{(i)}_\ell\frac{\partial}{\partial t^{(i)}_j}
\]
(\lean{bigD}); it maps $\fP_j$ to $\fP_j$.
A point $\rho\in(\C^k)^n$ is written as $n$ rows $\rho^{(i)}\in\C^k$, and
$\rho\phi(z)=(\rho^{(1)}\phi(z),\dots,\rho^{(n)}\phi(z))$. For $G\in\fP$ we write $G(z;\rho\phi(z))$ for the
value of $G$ at the point $z$ and $t^{(i)}_\ell=(\rho^{(i)}\phi(z))_\ell$ (\lean{polyPair}).

\begin{lemma}[the flow; \lean{isPairing\_polyPair}, \lean{polyPair\_one\_eq}]\label{lem:flow}
For every $\rho\in(\C^k)^n$ the map $G\mapsto\big(z\mapsto G(z;\rho\phi(z))\big)$ is a pairing on
$\fP$ for $\cD_0$, $i_0$; it is multiplicative, and its value at $z=1$ is $G(1;\rho)$.
\end{lemma}
\begin{proof}
By (A1)(iii), $\frac d{dz}(\rho^{(i)}\phi(z))_j=-z^{-i_0}\sum_\ell(\rho^{(i)}\phi(z))_\ell(S_0)_{\ell,j}(z)$ on
$\Dc$; apply the chain rule. $\phi(1)=I$.
\end{proof}

The module of the construction is $\fM=\fP^{n+1}$, whose elements are the tuples
$P=(P_0;P_1,\dots,P_n)$, with the operator $\Delta_0P=(\cD_0P_0;\cD_0P_1,\dots,\cD_0P_n)$
(\lean{Tup}, \lean{bigDvec}). The basic pairings are indexed by $\kappa\in\{0,\dots,n\}$ and
$\rho\in(\C^k)^n$:
\[
R_{\kappa,\rho}(P)(z)=P_\kappa\big(z;\rho\phi(z)\big),\qquad\text{and we put}\qquad \beta_\kappa=R_{\kappa,c}
\]
for the rational point $c=(c_{i,\ell})$ (\lean{CData.β}). For $\rho\in(\C^k)^n$ let
\begin{equation}\label{eq:Yrho}
Y_\rho=R_{0,\rho}+\sum_{i=1}^n\big(\rho^{(i)}\!\cdot\xi\big)\,R_{i,\rho},\qquad\text{in particular}\qquad
Y_c=\sum_{\kappa=0}^n\theta_\kappa\,\beta_\kappa
\end{equation}
(\lean{CData.Yρ}). By \eqref{eq:phif}, $Y_\rho(P)(z)$ is the value at $t=\rho\phi(z)$ of the form
$\Phi_P=P_0+\sum_iP_i\cdot(t^{(i)}\!\cdot f(z))$. At $z=1$,
\[
Y_c(P)(1)=P_0(1;c)+\sum_{i=1}^n\theta_i\,P_i(1;c),
\]
a linear form in $1,\theta_1,\dots,\theta_n$ with rational coefficients when $P$ has rational
coefficients. The whole proof consists in producing tuples $P$ for which the functions $Y_c(P)$
vanish to a high order at $z=0$, and in differentiating them at $z=1$.

\subsection{The datum of degree $D$}\label{ssec:frameD}
Fix $D\ge2$. The datum (\lean{CData.frame}) is: $\fM$, $\Delta_0$, $i_0$; the basic pairings
$R_{\kappa,\rho}$;
\[
W=\{P\in\fM:\ P_0\in\fP_D,\ P_1,\dots,P_n\in\fP_{D-1}\},
\]
generated by the tuples with one monomial $t^d$ in one component and $0$ elsewhere (\lean{Wmod},
\lean{monQ}, \lean{span\_monQ\_fin}); $\cQ_\cT=\{\beta_0,\dots,\beta_n\}$; and
\[
\cF=\Span_\C\{Y_\rho:\ \rho\in(\C^k)^n\}\ \cap\ \{Y:\ Y(a)(1)=0\ \text{ for all }a\in\cT\}.
\]
Thus $\cT$ is the \emph{orbit module} (\lean{mem\_frame\_T})
\[
\cT=\{P\in W:\ P_\kappa\big(z;c\,\phi(z)\big)=0\ \text{ for all }z\in\Dc,\ 0\le\kappa\le n\},
\]
the tuples of polynomials vanishing along the curve $z\mapsto(z;c\,\phi(z))$. Let also
\[
\cO_j=\{G\in\fP_j:\ G(z;c\,\phi(z))=0\ \text{ for all }z\in\Dc\},
\]
so that $\cT=\{P\in W:\ P_0\in\cO_D,\ P_i\in\cO_{D-1}\}$; $\cO=\bigoplus_j\cO_j$ is a homogeneous ideal
of $\fP$ (the map of Lemma~\ref{lem:flow} is multiplicative), stable under $\cD_0$.

\begin{lemma}[\lean{frame\_enough}, \lean{frame\_d1}, \lean{frame\_nil}]\label{lem:d1}
In the datum of degree $D$: \emph{(a)} every vector of $\C^s$ is $\ev(R)$ for some $R\in\cP$;
\emph{(b)} \emph{(D1)} holds for every admissible $\cN$ and every basis $C_1,\dots,C_r$ of $\cN$ modulo
$\cT$; \emph{(c)} \emph{(Nil)} holds.
\end{lemma}
\begin{proof}
(a) The value at $z=1$ of $R_{\kappa,\rho}$ on the generator with the monomial $t^d$ in the component
$\kappa'$ is $\rho^d$ if $\kappa=\kappa'$ and $0$ otherwise. If a vector $u\in\C^s$ is orthogonal to
all the $\ev(R_{\kappa,\rho})$, then for each $\kappa$ the polynomial $\sum_du_{\kappa,d}\rho^d$
vanishes at every point $\rho$, so $u=0$ (\lean{mono\_sep}, \lean{enough\_of\_sep}).

(b) (\lean{Quo.d1\_of\_enough}.) Let $\Phi\subset\Q^s$ be the set of the vectors $(p_a(1))_a$ with
$\sum_ap_aQ_a\in\cT$, and write $C_i=\sum_ac_{ia}Q_a$. \emph{The vectors $c_i(1)=(c_{ia}(1))_a$ are
linearly independent over $\Q$ modulo $\Phi$.} Indeed, let $\lambda\in\Q^r$ and $\sum_i\lambda_ic_i(1)\in\Phi$. Then
$\sum_i\lambda_iC_i-t=(z-1)\,w$ with $t\in\cT$ and $w\in W$; the left side is in $\cN$, and $\cN$ is
saturated in $W$, so $w\in\cN$ and $w=\sum_ip'_iC_i+t'$; hence $\sum_i(\lambda_i-(z-1)p'_i)C_i\in\cT$,
so $\lambda_i=(z-1)p'_i$ and $\lambda=0$. Therefore there are rational vectors $x_j\in\Q^s$,
orthogonal to $\Phi$, with $x_j\cdot c_i(1)=\delta_{ij}$ (\lean{dual\_surj}); by (a) there are
$R_j\in\cP$ with $\ev(R_j)=x_j$; they vanish at $1$ on $\cT$ and $R_j(C_i)(1)=\delta_{ij}$.

(c) $R_{\kappa,\rho}(P)$ is a polynomial in $z$ and in the entries of $\phi$, which are in the Nilsson
class by (A1)(iv) (\lean{nilP\_all}, \lean{Frame.nil\_of\_basic}).
\end{proof}

\begin{lemma}[\lean{frame\_ok}, \lean{kills\_of\_rational}]\label{lem:ok}
The datum of degree $D$ is good. More precisely: \emph{(F1)} holds by the definition of $\cF$;
\emph{(F3)} holds because $c\ne0$; and \emph{(F2)} holds in the following stronger form: $Y_c\in\cF$,
and if $a\in W$ and $Y_c(a)=0$ on $\Dc$, then $a\in\cT$.
\end{lemma}
\begin{proof}
$Y_c=\sum_\kappa\theta_\kappa\beta_\kappa$ vanishes on $\cT$ by the definition of $\cT$, so
$Y_c\in\cF$. Let
\[
\cN=\{a\in W:\ Y_c(a)=0\text{ on }\Dc\}=\Ann_W(\{Y_c\}),
\]
a finitely generated submodule stable under $\Delta_0$ (Lemma~\ref{lem:ann}). For $a\in\cN$ the
numbers $\beta_\kappa(a)(1)=a_\kappa(1;c)$ are \emph{rational}, because $\phi(1)=I$ and $c$ is rational
(\lean{polyPair\_rat}), and $\sum_\kappa\theta_\kappa\beta_\kappa(a)(1)=0$. Since
$1,\theta_1,\dots,\theta_n$ are linearly independent over $\Q$, $\beta_\kappa(a)(1)=0$ for every
$\kappa$. So each pairing $\beta_\kappa$ vanishes at $1$ on $\cN$, hence on $\Dc$ on $\cN$ by the
fibre lemma: $\cN\subset\cT$. For (F3): the $\theta_i$ are not $0$, so some $c_{i,\ell}\ne0$, and
$\beta_0$ takes the value $c_{i,\ell}^D\ne0$ at $z=1$ on the tuple $\big((t^{(i)}_{\ell})^D;0,\dots,0\big)$.
\end{proof}

This is the first of the two places where the hypothesis on $1,\theta_1,\dots,\theta_n$ is used. Note
the mechanism: a relation between \emph{functions}, $\sum\theta_\kappa\beta_\kappa(a)\equiv0$, is split
into its components by looking at the \emph{rational values at $z=1$} on a stable module.

\subsection{The slope of $\cN^*$}
For $j\ge0$ let $\cP^1$ be the complex span of the pairings $G\mapsto G(z;\rho\phi(z))$ on $\fP$, and
\[
H(j)=\dim\Big\{\big(R(t^d)(1)\big)_{|d|=j}\ :\ R\in\cP^1,\ R(G)(1)=0\ \text{for all }G\in\cO_j\Big\}
\]
(\lean{Hdeg}). This is the dimension of the space of the linear forms on the polynomials of degree
$j$ in $t$ with complex coefficients which vanish on the fibre at $z=1$ of $\cO_j$: the value at $z=1$
of the Hilbert function of the orbit ideal.

\begin{lemma}[\lean{EFDeg}, \lean{EFDimA}, \lean{EFDimF}, \lean{EFGrowth}]\label{lem:H}
\emph{(a)} $1\le H(j)\le(j+1)^{nk}$ for $j\ge0$.

\emph{(b)} In the datum of degree $D$:\quad $\dim\cA(\cT)\ge H(D)+nH(D-1)$\quad and\quad
$\dim\overline\cF\le H(D)$.

\emph{(c)} For every $\varepsilon_0>0$ there is $D\ge2$ with $(1-\varepsilon_0)H(D)\le H(D-1)$.
\end{lemma}
\begin{proof}
(a) The pairing at $\rho=c$ vanishes on $\cO_j$ and its value on $(t^{(i)}_{\ell})^j$ is $c_{i,\ell}^j\ne0$;
the number of monomials of degree $j$ is at most $(j+1)^{nk}$.

(b) A pairing $R^1\in\cP^1$ which vanishes at $1$ on $\cO_j$, $j=D$ or $D-1$, lifts to the pairing
$P\mapsto R^1(P_\kappa)$ on tuples, which is in $\cR(\cT)$ and whose vector $\ev$ is supported on the
generators of the component $\kappa$. Killing the components one after the other gives a chain of
subspaces of $\cA(\cT)$ whose successive quotients have dimensions $H(D),H(D-1),\dots,H(D-1)$
(\lean{finrank\_AT\_ge}). For the second inequality: for $Y$ in the span of the $Y_\rho$ and
$G\in\fP_{D-1}$,
\begin{equation}\label{eq:star1}
Y(0;\dots,G,\dots,0)(1)=\sum_{\ell=0}^m\xi_{\ell}\;Y\big(t^{(i)}_{\ell}G;0,\dots,0\big)(1)\qquad(G\text{ in the component }i\ge1),
\end{equation}
as one sees on $Y_\rho$ from \eqref{eq:Yrho}; so $\ev(Y)$ is determined by its part on the generators of
the component $0$, and this part lies in the space defining $H(D)$ when $Y\in\cF$
(\lean{finrank\_Fbar\_le}).

(c) Otherwise $H(D)>(1-\varepsilon_0)^{-1}H(D-1)$ for all $D\ge2$, so $H(D)>(1-\varepsilon_0)^{-(D-1)}$,
which contradicts (a) for $D$ large (\lean{exists\_slow\_growth}). No monotonicity of $H$ and no
Hilbert polynomial is used.
\end{proof}

\begin{proposition}[\lean{CData.system\_slope}]\label{prop:slope}
Assume \emph{(A2)}. For every $\varepsilon_0>0$ there are $D\ge2$, an admissible module $\cN^*$ of the
datum of degree $D$ with the properties of Lemma~\ref{lem:Nstar}\emph{(b)}, a basis $C_1,\dots,C_r$ of
$\cN^*$ modulo $\cT$ with matrix $B$, and $c_1\ge0$, such that the conclusion of
Proposition~\ref{prop:zero} holds, and, with $e=e(\cN^*)\ge1$,
\[
r\ \ge\ \big(1+n(1-\varepsilon_0)\big)\,e .
\]
\end{proposition}
\begin{proof}
Take $D$ from Lemma~\ref{lem:H}(c) and $\cN^*$ from Lemma~\ref{lem:Nstar}; Lemmas \ref{lem:d1} and
\ref{lem:ok} give the hypotheses of Proposition~\ref{prop:zero}, and $r=r(\cN^*)$ by
Lemma~\ref{lem:quo}(b). The module $W$ is admissible and $\cA(W)=0$, so $r(W)=\dim\cA(\cT)$ and
$e(W)=\dim\overline\cF$; the maximality of the slope of $\cN^*$ gives
$\dim\cA(\cT)\cdot e\le r\cdot\dim\overline\cF$ (\lean{Frame.slope\_top}), and by Lemma~\ref{lem:H}(b)
\[
\big(H(D)+nH(D-1)\big)\,e\ \le\ r\,H(D).\qedhere
\]
\end{proof}

\noindent \emph{Examples.} For $g=e^z$ one has $f=(1,e^z)$, the orbit ideal is
generated by a linear form, $H\equiv1$, and the construction reduces to the classical Pad\'e
approximation $p_0+p_1e^z$; for $(e,e^2)$ in the system $(1,e^z,e^{2z})$ the maximal slope is $3$ and
$\cN^*/\cT$ is the module of the Hermite--Pad\'e approximants $p_0+p_1e^z+p_2e^{2z}$. These examples are not
part of the formalization.  See \cite[Chapter 2]{Shidlovskii} for details about Hermite--Pad\'e approximants of exponential functions. 

From now on $\varepsilon_0$, $D$, $\cN^*$, $C_1,\dots,C_r$, $B$, $c_1$, $e$ are fixed as in
Proposition~\ref{prop:slope}, and $s$ is the number of generators of $W$.

\section{The auxiliary polynomial}\label{sec:aux}

\subsection{Coordinates on $\cF$: formula (5.1)}
Let $\cN_0=\Ann_W(\{\beta_1,\dots,\beta_n\})=\{P\in W:\ P_1,\dots,P_n\in\cO_{D-1}\}$ (\lean{CData.N0}).

\begin{lemma}[\lean{N0\_adm}, \lean{N0\_split}, \lean{F\_lift}, \lean{F\_dual}, \lean{F\_sep}, \lean{exists\_coords}]\label{lem:coord}
$\cN_0$ is admissible, and $P-(P_0;0,\dots,0)\in\cT$ for $P\in\cN_0$. Let $C^0_1,\dots,C^0_\theta$ be a
basis of $\cN_0$ modulo $\cT$. Then:

\emph{(a) (duality)} for every $w\in\C^\theta$ there is $Y\in\cF$ with $Y(C^0_b)(1)=w_b$ for all $b$;

\emph{(b) (separation)} if $Y\in\cF$ and $Y(C^0_b)(1)=0$ for all $b$, then $Y(a)=0$ on $\Dc$ for all
$a\in W$;

\emph{(c) (coordinates)} for every $P\in W$ there are series $\chi_1,\dots,\chi_\theta\in\EG$ (depending
on $P$ only) such that
\begin{equation}\label{eq:coord}
Y(P)(z)=\sum_{b=1}^\theta\chi_b(z)\;Y(C^0_b)(z)\qquad\text{for all }Y\in\cF,\ z\in\Dc .
\end{equation}
\end{lemma}
\begin{proof}
For $Y$ in the span of the $Y_\rho$, $G\in\fP$ and $z\in\Dc$,
\begin{equation}\label{eq:star}
Y(0;\dots,G,\dots,0)(z)=\sum_{\ell=0}^mf_{\ell}(z)\;Y\big(t^{(i)}_\ell G;0,\dots,0\big)(z)\qquad(G\text{ in the component }i\ge1).
\end{equation}
Indeed for $Y=Y_\rho$ the left side is $(\rho^{(i)}\!\cdot\xi)\,G(z;\rho\phi(z))$ and the right side is
$\big(\sum_\ell f_\ell(z)(\rho^{(i)}\phi(z))_\ell\big)G(z;\rho\phi(z))$; they agree by \eqref{eq:phif}
(\lean{Ysp\_le\_starZ}). At $z=1$ this is \eqref{eq:star1}.

\emph{Lifting.} For every $R\in\cR(\cT)$ there is $Y\in\cF$ with $Y(G;0,\dots,0)=R(G;0,\dots,0)$ for all
$G$. Write the restriction of $R$ to the tuples $(G;0,\dots,0)$ as $\sum_ac_a\,G(z;\rho_a\phi(z))$ and put
$Y=\sum_ac_aY_{\rho_a}$. For $a\in\cT$, by \eqref{eq:star1},
$Y(a)(1)=R(a_0;0,\dots,0)(1)+\sum_{i,\ell}\xi_\ell\,R(t^{(i)}_\ell a_i;0,\dots,0)(1)=0$, because the tuples
$(a_0;0,\dots,0)$ and $(t^{(i)}_\ell a_i;0,\dots,0)$ are in $\cT$ ($\cO$ is an ideal). So $Y\in\cF$.

(a) By (D1) for $\cN_0$ (Lemma~\ref{lem:d1}(b)) there is $R\in\cR(\cT)$ with $R(C^0_b)(1)=w_b$; lift it
to $Y$. Since $C^0_b$ differs from $((C^0_b)_0;0,\dots,0)$ by an element of $\cT$, on which both $R$ and
$Y$ vanish at $1$, $Y(C^0_b)(1)=R(C^0_b)(1)$.

(b) $Y\in\cR(\cT)$ vanishes at $1$ on $\cN_0=\sum\Q[z]C^0_b+\cT$, hence on $\Dc$ on $\cN_0$, in
particular on all the tuples $(G;0,\dots,0)$, $G\in\fP_D$; by \eqref{eq:star} it vanishes on $W$.

(c) For $G\in\fP_D$ the tuple $(G;0,\dots,0)$ is in $\cN_0$, so it is congruent modulo $\cT$ to
$\sum_bx_b(G)C^0_b$ with $x_b(G)\in\Q[z]$. By \eqref{eq:star}, and since $Y\in\cF$ vanishes on $\cT$ on
$\Dc$, \eqref{eq:coord} holds with
\[
\chi_b=x_b(P_0)+\sum_{i=1}^n\sum_{\ell=0}^mf_{\ell}\cdot x_b\big(t^{(i)}_{\ell}P_i\big),
\]
which is in $\EG$ because the $f_{\ell}$ are $E$-functions.
\end{proof}

In formula \eqref{eq:coord} the coordinates are taken with respect to a second quotient basis of the
same kind as the $C_i$; no field of rational functions is needed. Note that
$\theta=r(\cN_0)$, and that by (a), (b) the map $Y\mapsto(Y(C^0_b)(1))_b$ identifies the restrictions
to $W$ of the elements of $\cF$ with $\C^\theta$.

\subsection{The rank step}
The functions $Y(P)$, $Y\in\cF$, are controlled by the $\theta$ series $\chi_b(P)$. But
only $e=e(\cN^*)\le\theta$ of them are needed when $P\in\cN^*$. This is a pointwise
statement near $z=1$, extended to $\Dc$ by the identity theorem.

\begin{lemma}[\lean{rank\_reduce}]\label{lem:rank}
Let $\Psi=(\Psi_{i,b})$ be an $r\times\theta$ matrix of entire functions, $\Lambda=(\Lambda_{b',b})$ a
$\theta\times\theta$ matrix of functions continuous at $1$ with $\Lambda(1)=I$, $G_1=(G_{1;i,j})$ an
$r\times e$ matrix of functions, and $A=(A_{j,b'})$ an $e\times\theta$ matrix of constants, such that
\[
\sum_b\Lambda_{b',b}(z)\Psi_{i,b}(z)=\sum_jA_{j,b'}\,G_{1;i,j}(z)\qquad(z\in\Dc),
\]
and such that $A$ and $G_1(1)$ have rank $e$. Then there are $e$ columns $B_0$ and $e$ rows $I_0$ such
that $\delta_0(z):=\det\Psi_{I_0,B_0}(z)$ satisfies $\delta_0(1)\ne0$, and for every vector
$y=G_1a$ $(a\in\C^e)$ of functions differentiable on $\Dc$,
\[
\delta_0(z)\,y_i(z)=\sum_{j=1}^e\Psi_{i,B_0(j)}(z)\,\Big(\adj\big(\Psi_{I_0,B_0}(z)\big)\,y_{I_0}(z)\Big)_j\qquad(z\in\Dc,\ 1\le i\le r).
\]
\end{lemma}
\begin{proof}
Choose $B_0$ with $\det A_{\cdot,B_0}\ne0$ and $I_0$ with $\det G_1(1)_{I_0,\cdot}\ne0$
(\lean{exists\_minor}). Near $z=1$ the matrix $\Lambda(z)$ is invertible, so
$\Psi(z)=G_1(z)\,\widetilde H(z)$ with $\widetilde H(z)=A\,\tr\Lambda(z)^{-1}$, $\widetilde H(1)=A$. Hence
$\Psi_{I_0,B_0}(z)=G_1(z)_{I_0,\cdot}\,\widetilde H(z)_{\cdot,B_0}$, which is invertible at $z=1$; and
for $y=G_1a$, near $1$,
$y=\Psi_{\cdot,B_0}\,\widetilde H_{\cdot,B_0}^{-1}\,a=\Psi_{\cdot,B_0}\,\Psi_{I_0,B_0}^{-1}\,y_{I_0}$.
Multiplying by $\delta_0$ gives the identity near $z=1$. Both sides are differentiable on the
connected open set $\Dc$, so it holds on $\Dc$.
\end{proof}

\begin{lemma}[\lean{Frame.exists\_Yfam}]\label{lem:Yfam}
There are $Y_1,\dots,Y_e\in\cF$ such that: no nontrivial combination $\sum_jc_jY_j$ vanishes at $1$ on
$\cN^*$; and every $Y\in\cF$ coincides on $\cN^*$, identically on $\Dc$, with a combination
$\sum_ja_jY_j$.
\end{lemma}
\begin{proof}
Lift a basis of $\overline\cF$ modulo $\overline\cF\cap\cA(\cN^*)$; use the fibre lemma for the second
assertion.
\end{proof}

\begin{proposition}[\lean{Frame.exists\_reduction}, \lean{SData.exists\_reduction}]\label{prop:red}
There are series $E_{i,j}\in\EG$ $(1\le i\le r,\ 1\le j\le e)$, indices $I_0(1),\dots,I_0(e)\in\{1,\dots,r\}$,
an entire function $\delta_0$ with $\delta_0(1)\ne0$, and entire functions $\alpha_{j,s}$
$(1\le j,s\le e)$ such that for every $Y\in\cF$, every $p\in\Q[z]^r$ and $z\in\Dc$,
\begin{equation}\label{eq:club}
\delta_0(z)\cdot Y\Big(\sum_ip_iC_i\Big)(z)=\sum_{j=1}^e\Big(\sum_{i=1}^rp_i(z)E_{i,j}(z)\Big)\cdot\sum_{s=1}^e\alpha_{j,s}(z)\,Y\big(C_{I_0(s)}\big)(z).
\end{equation}
\end{proposition}
\begin{proof}
Let $\Psi_{i,b}$ be the function of the series $\chi_b(C_i)$ of Lemma~\ref{lem:coord}(c); let
$Y^1,\dots,Y^\theta\in\cF$ be the dual family of Lemma~\ref{lem:coord}(a),
$Y^{b'}(C^0_b)(1)=\delta_{b'b}$, and $\Lambda_{b',b}=Y^{b'}(C^0_b)$; let $Y_1,\dots,Y_e$ be as in
Lemma~\ref{lem:Yfam}, $G_{1;i,j}=Y_j(C_i)$, and $A_{j,b'}$ such that $Y^{b'}=\sum_jA_{j,b'}Y_j$ on
$\cN^*$. By \eqref{eq:coord} for $Y^{b'}$ and $P=C_i$,
\[
\sum_b\Lambda_{b',b}\Psi_{i,b}=Y^{b'}(C_i)=\sum_jA_{j,b'}G_{1;i,j}\qquad\text{on }\Dc .
\]
\emph{$A$ has rank $e$}: for every $Y\in\cF$ the element $Y-\sum_bY(C^0_b)(1)\,Y^b$ vanishes on $W$ by
separation, so the restrictions of the $Y^{b'}$ to $\cN^*$ span the restrictions of $\cF$, of which
the $Y_j$ are a basis. \emph{$G_1(1)$ has rank $e$}: if $\sum_jc_jY_j(C_i)(1)=0$ for all $i$ then
$\sum_jc_jY_j$ vanishes at $1$ on $\cN^*=\sum\Q[z]C_i+\cT$, so $c=0$. Apply Lemma~\ref{lem:rank} to
$y_i=Y(C_i)$, which is $G_1a$ by Lemma~\ref{lem:Yfam}; put $E_{i,j}=\chi_{B_0(j)}(C_i)$, let
$\alpha_{j,s}$ be the entries of $\adj\Psi_{I_0,B_0}$, and use $Y(\sum p_iC_i)=\sum p_iY(C_i)$.
\end{proof}

So only the $e$ functions $\psi_j=\sum_ip_iE_{i,j}$ have to vanish to a high order at $0$; this is what
makes the count of Siegel's lemma match the slope $r/e$.

\subsection{Siegel's lemma}
For integers $\pi_{i,\nu}$ $(1\le i\le r,\ 0\le\nu<M)$ put (\lean{polS}, \lean{psiS})
\[
p_i=\sum_{\nu<M}\pi_{i,\nu}\frac{z^\nu}{\nu!}\in\Q[z],\qquad \psi_j=\sum_{i=1}^rp_iE_{i,j}\in\Q[[z]]\quad(1\le j\le e),\qquad
P=\sum_{i=1}^rp_iC_i\in\cN^* .
\]

\begin{lemma}[\lean{siegel\_eg}, \lean{psiS\_bound}]\label{lem:siegel}
There is an integer $C_0\ge1$, depending only on the $E_{i,j}$, such that for all integers
$M,K,Q\ge1$ with
\begin{equation}\label{eq:S}
e\,K\,Q+e\,M\ \le\ r\,M\,Q
\end{equation}
there are integers $\pi_{i,\nu}$, not all zero, with $|\pi_{i,\nu}|\le C_0^{MQ}$, such that every
$\psi_j$ vanishes at $0$ to order at least $K$. Moreover there is $C\ge1$ such that, whenever the
$\psi_j$ vanish to order $K$ and $|\pi_{i,\nu}|\le B$,
\[
|\psi_j(z)|\ \le\ rMBC\cdot\frac{(2CR)^K}{K!}\cdot\exp(2CR)\qquad(|z|\le R).
\]
\end{lemma}
\begin{proof}
Let $C$ be a common constant for (E2), (E3) for all the $E_{i,j}$ (\lean{eg\_uniform}). The coefficient
of $z^N/N!$ in $\psi_j$ is $\sum_i\sum_\nu\binom N\nu\pi_{i,\nu}a_{N-\nu}(E_{i,j})$. The conditions
$N<K$, multiplied by a common denominator $\Delta\le C^K$, are $eK$ linear equations with integer
coefficients of absolute value at most $(2C^2)^K$ in $rM$ unknowns, and $rM-eK\ge eM/Q$ by
\eqref{eq:S}. Siegel's lemma (in Mathlib) gives a nonzero solution with
$|\pi|\le\big(rM(2C^2)^K\big)^{eK/(rM-eK)}\le C_0^{MQ}$, $C_0=(4C^2)^{r^2}$. The bound for $\psi_j$ is the
bound for the tail of its series.
\end{proof}

Condition \eqref{eq:S} says $K\le(r/e-1/Q)M$.

\subsection{Orders at $0$ and bounds near $1$}

\begin{lemma}[\lean{Frame.exists\_aux}; \lean{order\_of\_reduction}, \lean{bound\_of\_reduction}]\label{lem:cons}
There are an integer $c_2\ge0$, a constant $C_1\ge1$ and a radius $r_0\in(0,1)$, depending only on the
choices made so far, such that for all $M$, all integers $\pi_{i,\nu}$ with $|\pi_{i,\nu}|\le B$ and all
$K$ such that the $\psi_j$ vanish at $0$ to order at least $K$:

\emph{(a)} for every $Y\in\cF$, $Y(P)$ is in the Nilsson class at $0$ of order at least $K-c_2$;

\emph{(b)} for every $Y\in\cF$ there is $C_Y$, independent of $M,\pi,B,K$, with
\[
|Y(P)(z)|\ \le\ C_Y\cdot M\,B\cdot\frac{C_1^K}{K!}\qquad(|z-1|\le r_0).
\]
\end{lemma}
\begin{proof}
(a) The entire function $\delta_0$ is not identically zero, so $\delta_0=z^a\delta_1$ with $\delta_1$
analytic and nonzero at $0$, and $1/\delta_0$ has order $\ge-a$ at $0$ (\lean{exists\_order\_zero}). The
function of a series of $\EG$ whose first $K$ coefficients vanish is $z^K$ times an entire function,
of order $\ge K$ (\lean{nilssonGE\_efun\_of\_coeff\_zero}). The functions $\alpha_{j,s}$ are entire,
and the finitely many functions $Y_j(C_{I_0(s)})$ have a common lower bound for their orders
(\lean{nilsson\_common}). By \eqref{eq:club} this gives the order of $Y_j(P)$, and every $Y\in\cF$ is a
combination of the $Y_j$ on $\cN^*\ni P$.

(b) Since $\delta_0(1)\ne0$ there is $r_0\in(0,1)$ with $\delta_0\ne0$ on the closed disc
$|z-1|\le r_0$ (\lean{exists\_ball\_ne\_zero}). On this compact subset of $\Dc$ the functions
$\delta_0^{-1}\sum_s\alpha_{j,s}Y(C_{I_0(s)})$ are continuous, hence bounded, and \eqref{eq:club} gives
$|Y(P)(z)|\le C'_Y\sum_j|\psi_j(z)|$; use Lemma~\ref{lem:siegel} with $R=2$.
\end{proof}

The multipliers have the denominator $\delta_0$, which does not vanish near $1$; so no maximum
principle is needed to control them.

\section{The linear forms}\label{sec:forms}

Recall $\beta_\kappa=R_{\kappa,c}\in\cR(\cT)$ and $Y_c=\sum_\kappa\theta_\kappa\beta_\kappa\in\cF$. Put
\[
m_{\kappa,i}=\beta_\kappa(C_i)(1)=(C_i)_\kappa(1;c)\in\Q,\qquad m_i=(m_{\kappa,i})_{0\le\kappa\le n}\in\Q^{n+1}\quad(1\le i\le r),
\]
so that $Y_c(C_i)(1)=\sum_\kappa\theta_\kappa m_{\kappa,i}$. For $p\in\Q[z]^r$ let $p^{[k]}$ be the
recursion \eqref{eq:iter} for the system \eqref{eq:quo}, with $B$ in place of $A_0$ (\lean{iterQ}).

\begin{lemma}[\lean{Frame.Quo.deriv\_form}]\label{lem:deriv}
For $R\in\cR(\cT)$, $p\in\Q[z]^r$, $P=\sum_ip_iC_i$ and $k\ge0$:
\[
\frac{d^k}{dz^k}\,R(P)\,\Big|_{z=1}=\sum_{i=1}^rp^{[k]}_i(1)\;R(C_i)(1).
\]
\end{lemma}
\begin{proof}
$R(P)$ is the remainder $R(p,y_R)$ for the solution $y_R$ of \eqref{eq:quo}; apply \eqref{eq:iterder}.
\end{proof}

So the derivatives at $1$ of the functions $\beta_\kappa(P)$ and $Y_c(P)$ are computed by the
\emph{same} vectors $p^{[k]}(1)$ which appear in the zero estimate. The forms are plain
derivatives, and all the sizes come from Cauchy's inequalities.

\begin{lemma}[\lean{intPoly\_polS}, \lean{iterQ\_eval\_one\_int}, \lean{exists\_common\_den}]\label{lem:int}
Let $d_B\ge1$ be an integer with $d_BB\in M_r(\Z[z])$. If $d\,p_i\in\Z[z]$ for all $i$, then
$d\,d_B^{\,k}\,p^{[k]}_i\in\Z[z]$, hence $d\,d_B^{\,k}\,p^{[k]}_i(1)\in\Z$. For $p_i=\sum_{\nu<M}\pi_{i,\nu}z^\nu/\nu!$
one can take $d=(M-1)!$.
\end{lemma}

\begin{lemma}[Cauchy; \lean{Frame.pair\_bound}, \lean{Frame.iteratedDeriv\_le}]\label{lem:cauchy}
\emph{(a)} For $R\in\cP$ there is $C_R$ with $|R(\sum_ip_iC_i)(z)|\le C_R\sum_i|p_i(z)|$ for
$|z-1|\le r_0$ and all $p$.
\emph{(b)} If $R\in\cP$, $a\in\fM$ and $|R(a)(z)|\le C$ for $|z-1|\le r_0$, then
$|R(a)^{(k)}(1)|\le k!\,C\,r_0^{-k}$.
\end{lemma}

\begin{proposition}[the package of linear forms; \lean{Frame.forms\_package}, \lean{SData.forms}]\label{prop:forms}
There are integers $c_2\ge0$, $d_B,d_\beta,C_0,C_1\ge1$, a radius $r_0\in(0,1)$ and constants
$A_1,A_2\ge0$ such that the following holds. Let $M,K,Q\ge1$ be integers satisfying \eqref{eq:S} and
\begin{align}
M\,r\,s+(c_1+1)\,e\,s+e\,s\,c_2&\ \le\ e\,s\,K+M,\label{eq:Z1}\\
M\,r+e\,c_2+c_1+1&\ \le\ e\,K+M.\label{eq:Z2}
\end{align}
Then there are an integer $k_0\ge0$ with $k_0+eK\le Mr+ec_2+c_1$ and vectors
$b_0,\dots,b_{k_0-1}\in\Z^{n+1}$ such that:
\begin{itemize}\itemsep1pt
\item[(i)] a vector $u\in\Q^{n+1}$ is orthogonal to all the $b_k$ if and only if it is orthogonal to
all the $m_i$ (so the $b_k$ and the $m_i$ span the same subspace of $\Q^{n+1}$);
\item[(ii)] $|b_k(\kappa)|\le\cH$, where, with $D_{k_0}=(M-1)!\,d_B^{\,k_0}\,d_\beta$,
\[
\cH=D_{k_0}\cdot k_0!\cdot A_1\,C_0^{MQ}\cdot r_0^{-k_0};
\]
\item[(iii)] $\big|\sum_{\kappa=0}^n\theta_\kappa\,b_k(\kappa)\big|\le\cE$, where
\[
\cE=D_{k_0}\cdot k_0!\cdot A_2\,M\,C_0^{MQ}\,\frac{C_1^K}{K!}\cdot r_0^{-k_0}.
\]
\end{itemize}
Moreover the vectors $m_i$ are not all zero.
\end{proposition}
\begin{proof}
Let $\pi$ be given by Lemma~\ref{lem:siegel} (this uses \eqref{eq:S}), $B=C_0^{MQ}$, and $p$, $P$ as
there; $p\ne0$ and $\deg p_i\le N:=M-1$. By Lemma~\ref{lem:cons}(a), $Y(P)$ has order at least
$\kappa:=K-c_2$ for every $Y\in\cF$. Apply Proposition~\ref{prop:zero} with
\[
\tau=Mr-eK+ec_2,\qquad\alpha=1 .
\]
Its hypotheses hold: \eqref{eq:kappa} is \eqref{eq:Z1}; $(N+1)r-\tau=e\kappa$; $\tau\ge0$ because
$eK\le rM$ by \eqref{eq:S}; and $\tau\le N-c_1$ is \eqref{eq:Z2}. Let $k_0=\tau+c_1-1$ (or $0$ if this
is negative) and $v_{k,i}=p^{[k]}_i(1)$, $0\le k<k_0$. The matrix $(v_{k,i})$ has rank $r$, so its
kernel is trivial: if $\sum_iv_{k,i}x_i=0$ for all $k$ then $x=0$ (\lean{inj\_of\_rank},
\lean{inj\_rat\_of\_rank}). Let $d_\beta$ be a common denominator of the $m_{\kappa,i}$ and
\[
b_k(\kappa)=D_{k_0}\sum_{i=1}^rv_{k,i}\,m_{\kappa,i}=D_{k_0}\,\frac{d^k}{dz^k}\beta_\kappa(P)\Big|_{z=1}
\]
(Lemma~\ref{lem:deriv}). These are integers by Lemma~\ref{lem:int}.

(i) If $u\perp m_i$ for all $i$ then clearly $u\perp b_k$. Conversely, if $u\perp b_k$ for all $k$,
then $\sum_iv_{k,i}\big(\sum_\kappa u_\kappa m_{\kappa,i}\big)=0$ for all $k<k_0$, hence
$\sum_\kappa u_\kappa m_{\kappa,i}=0$ for all $i$.

(ii) For $|z-1|\le r_0$ we have $|z|\le2$ and $|p_i(z)|\le B\exp(2)$, so by Lemma~\ref{lem:cauchy}
$|\beta_\kappa(P)^{(k)}(1)|\le k!\,r_0^{-k}\,C_{\beta_\kappa}rB\exp(2)$; and
$k!\,r_0^{-k}\le k_0!\,r_0^{-k_0}$.

(iii) By \eqref{eq:Yrho} and Lemma~\ref{lem:deriv},
$\sum_\kappa\theta_\kappa b_k(\kappa)=D_{k_0}\,Y_c(P)^{(k)}(1)$; use Lemma~\ref{lem:cons}(b) for $Y=Y_c$ and
Lemma~\ref{lem:cauchy}(b).

Finally, if all the $m_{\kappa,i}$ were $0$, each $\beta_\kappa\in\cR(\cT)$ would vanish at $1$ on the
$C_i$, hence on $\cN^*$, hence on $\Dc$ on $\cN^*$, and $\cN^*\subset\cT$ by the definition of $\cT$:
impossible, $\cN^*$ being admissible (\lean{vanish\_of\_C}).
\end{proof}

The package no longer mentions the datum: it is a statement about the numbers $\theta_\kappa$, the
rational vectors $m_i$, and integer vectors $b_k$ (\lean{SData.forms}).

\section{Arithmetic}\label{sec:arith}

\begin{lemma}[\lean{transfer\_full}]\label{lem:full}
Let $\vartheta\in\C^\ell$, $H\ge1$, $\epsilon\ge0$, and let $b_1,\dots,b_T\in\Z^\ell$ span $\Q^\ell$, with
$|b_k(\iota)|\le H$ and $|\sum_\iota b_k(\iota)\vartheta_\iota|\le\epsilon$. Then
$|\vartheta_\iota|\le \ell!\,\epsilon\,H^{\ell-1}$ for every $\iota$.
\end{lemma}
\begin{proof}
Choose $\ell$ of the $b_k$ with nonzero determinant $\mathcal D$; it is an integer, so $|\mathcal D|\ge1$.
By Cramer's rule $\vartheta_\iota\mathcal D$ is the determinant in which the column $\iota$ is
replaced by the numbers $\sum_{\iota'}b_k(\iota')\vartheta_{\iota'}$.
\end{proof}

\begin{lemma}[the transfer lemma; \lean{transfer\_sub}]\label{lem:transfer}
Let $d\ge1$, let $\vartheta_1,\dots,\vartheta_d\in\C$ be linearly independent over $\Q$, and let
$m_1,\dots,m_r\in\Q^d$ be vectors, not all zero, which do not span $\Q^d$. Then there is $c>0$,
depending only on $\vartheta$ and the $m_i$, such that: whenever $b_1,\dots,b_T\in\Z^d$ span the same
subspace of $\Q^d$ as the $m_i$, with $|b_k(\iota)|\le H$, $H\ge1$, and
$|\sum_\iota b_k(\iota)\vartheta_\iota|\le\epsilon$, then
\[
c\ \le\ \epsilon\,H^{d-2}.
\]
\end{lemma}
\begin{proof}
Induction on $d$, eliminating one coordinate at a time. Let $V\subsetneq\Q^d$ be the span of the
$m_i$ and $u\in\Q^d$ a nonzero vector orthogonal to $V$, with $u_{\iota_0}\ne0$. For $b\in V$,
$b(\iota_0)=-\sum_{\iota\ne\iota_0}(u_\iota/u_{\iota_0})b(\iota)$, hence
\[
\sum_\iota b(\iota)\vartheta_\iota=\sum_{\iota\ne\iota_0}b(\iota)\,\vartheta'_\iota,\qquad
\vartheta'_\iota=\vartheta_\iota-\frac{u_\iota}{u_{\iota_0}}\vartheta_{\iota_0}.
\]
The $d-1$ numbers $\vartheta'_\iota$ are linearly independent over $\Q$, the projection forgetting
the coordinate $\iota_0$ is injective on $V$, and it preserves integrality, the bound $H$ and the
value of the form. If the image of $V$ is everything, Lemma~\ref{lem:full} gives
$|\vartheta'_\iota|\le(d-1)!\,\epsilon H^{d-2}$ with $\vartheta'_\iota\ne0$; otherwise apply the
induction hypothesis in dimension $d-1$ and use $H\ge1$.
\end{proof}

No $\Z$-basis of a lattice is needed in this lemma, only the fact that a nonzero integer has
absolute value $\ge1$.

\begin{lemma}[the final choice of the parameter; \lean{endgame\_int}, from \lean{ExpAlpha.measure\_endgame}]\label{lem:endgame}
Let $d\ge2$, $\vartheta\in\C^d$ with $\vartheta_{\iota_0}\ne0$ for some $\iota_0$, and
$\delta,\varepsilon>0$ with
\[
d\,\delta<1,\qquad(1+\delta)^2(d-1)\ \le\ (d-1+\varepsilon)(1-d\,\delta).
\]
Suppose that for every integer $H\ge H_1$ there are integer vectors $q_1,\dots,q_T\in\Z^d$ spanning
$\Q^d$ with
\[
|q_k(\iota)|\le(H^H)^{1+\delta},\qquad\Big|\sum_\iota q_k(\iota)\vartheta_\iota\Big|\le(H^H)^{-(d-1-2\delta)} .
\]
Then there is $C>0$ such that for all $x\in\Z^d\setminus\{0\}$ and $X\ge1$ with $|x_\iota|\le X$:
\ $|\sum_\iota x_\iota\vartheta_\iota|\ge C\,X^{-(d-1+\varepsilon)}$.
\end{lemma}
\begin{proof}
This is the last step of the paper \cite{Exp}, verified there for forms with coefficients in the ring
of integers of a number field; here the field is $\Q$. Let $\Lambda=\sum x_\iota\vartheta_\iota$. For
$H\ge H_1$ choose $d-1$ of the $q_k$ with $\mathcal D=\det(x,q_{k_1},\dots,q_{k_{d-1}})\ne0$; as
$|\mathcal D|\ge1$, Cramer's rule gives, with $L=H^H$,
\[
|\vartheta_{\iota_0}|\ \le\ d!\,\Big(|\Lambda|\,L^{(1+\delta)(d-1)}+X\,L^{-(1-d\delta)}\Big).
\]
Take the least $H\ge H_1$ for which the second term is at most $|\vartheta_{\iota_0}|/2$. Then
$|\Lambda|\ge|\vartheta_{\iota_0}|/(2\,d!\,L^{(1+\delta)(d-1)})$, and by the minimality of $H$ and
$H^H\le((H-1)^{H-1})^{1+\delta}$ for $H$ large, $L^{1-d\delta}\le(C'X)^{1+\delta}$; the hypothesis on
$\delta,\varepsilon$ gives $L^{(1+\delta)(d-1)}\le C''X^{d-1+\varepsilon}$.
\end{proof}

\begin{lemma}[numerics; \lean{numerics}]\label{lem:num}
Let $n,e,r,s\ge1$, $c_1,c_2\ge0$, $d_B,d_\beta,C_0,C_1\ge1$ be integers, $r_0\in(0,1)$,
$A_1,A_2\ge0$, and $0<\delta\le\frac12$ with
\[
(1+n-\delta)\,e\ \le\ r .
\]
Then there are $Q\ge1$ and $M_1$ such that for every $M\ge M_1$ there is $K\ge1$ for which
\eqref{eq:S}, \eqref{eq:Z1}, \eqref{eq:Z2} hold and, for every $k_0$ with $k_0+eK\le Mr+ec_2+c_1$, the
quantities $\cH$, $\cE$ of Proposition~\ref{prop:forms} satisfy
\[
\cH\ \le\ (M^M)^{1+\delta},\qquad\cE\ \le\ (M^M)^{-(n-2\delta)} .
\]
\end{lemma}
\begin{proof}
Take $Q=2es+\lceil2(e+1)/\delta\rceil$ and $K=\lfloor(rMQ-eM)/(eQ)\rfloor$, the largest integer
satisfying \eqref{eq:S}; so $eQ(K+1)>rMQ-eM$. Since $Q\ge2es$, the defect $rM-eK<eM/Q+e$ is at most
$M/(2s)+e$, which gives \eqref{eq:Z1} for $M\ge2(c_1+2+c_2)es$; similarly $Q\ge2e$ gives \eqref{eq:Z2}
for $M\ge2(e+ec_2+c_1+1)$ (\lean{num\_K}). For $k_0\le Mr-eK+ec_2+c_1$ one gets
$k_0\le tM$ with $t=e/Q+\delta/8$ and $k_0<M$ (\lean{num\_T}), and, using the hypothesis on $r/e$,
$K\ge\nu M$ with $\nu=1+n-\delta-1/Q-\delta/8\ge1$ (\lean{num\_nu}). Now
$(M-1)!\le M^M$, $k_0!\le M^{k_0}\le(M^M)^t$, and all the other factors of $\cH$ are bounded by $G^M$
with a constant $G$; and $G^M\le(M^M)^{\delta/8}$ for $M$ large. So $\cH\le(M^M)^{1+t+\delta/8}$ and
$1+t+\delta/8\le1+\delta$ because $e/Q\le\delta/2$ (\lean{num\_size}). For $\cE$ there is the
additional factor $C_1^K/K!\le C_1^{rM}\exp(rM)(M^M)^{-\nu}$ (as $\nu M\le K\le rM$), so
$\cE\le(M^M)^{1+t+\delta/8-\nu}$, and $1+t+\delta/8-\nu=e/Q+1/Q+\tfrac38\delta+\delta-n\le-(n-2\delta)$
because $e/Q+1/Q\le\delta/2$ (\lean{num\_small}, \lean{num\_exps}).
\end{proof}

\section{End of the proof of Theorem \ref{thm:main}}\label{sec:end}

\emph{The case $n=0$} (\lean{measure\_zero}): $|h_0|\ge1\ge H^{-\varepsilon}$.

\emph{The case $n\ge1$} (\lean{measure\_of\_forms}, \lean{measure\_pos}). Let $\varepsilon>0$. Put
\[
\delta=\frac{\varepsilon}{3n+(n+1)n+(n+1)\varepsilon+1},\qquad\varepsilon_0=\frac\delta n .
\]
Then $(n+1)\delta<1$, $\delta\le\frac12$, and $(1+\delta)^2n\le(n+\varepsilon)(1-(n+1)\delta)$
(\lean{delta\_ineq}). Apply Proposition~\ref{prop:slope} with this $\varepsilon_0$: we get $D$,
$\cN^*$, the $C_i$, and $r\ge(1+n(1-\varepsilon_0))e=(1+n-\delta)e$. Let $Q$, $M_1$ be given by
Lemma~\ref{lem:num} for the constants of Proposition~\ref{prop:forms}. For every $M\ge M_1$ we obtain
integer vectors $b_0,\dots,b_{k_0-1}\in\Z^{n+1}$, spanning the same subspace $V$ of $\Q^{n+1}$ as the
$m_i$, with
\begin{equation}\label{eq:final}
|b_k(\kappa)|\le(M^M)^{1+\delta},\qquad\Big|\sum_{\kappa=0}^n\theta_\kappa b_k(\kappa)\Big|\le(M^M)^{-(n-2\delta)} .
\end{equation}

\emph{The dichotomy: $V=\Q^{n+1}$.} $V\ne0$ by the last assertion of Proposition~\ref{prop:forms}.
Suppose $V\ne\Q^{n+1}$. By Lemma~\ref{lem:transfer} with $d=n+1$ and
$\vartheta=(1,\theta_1,\dots,\theta_n)$ --- this is the second use of the linear independence of
$1,\theta_1,\dots,\theta_n$ over $\Q$ --- there is $c>0$, independent of $M$, with
\[
c\ \le\ (M^M)^{-(n-2\delta)}\cdot(M^M)^{(1+\delta)(n-1)}=(M^M)^{-(1-(n+1)\delta)}
\]
for all $M\ge M_1$, which is false for $M$ large since $(n+1)\delta<1$.

\emph{The end.} So for every $M\ge M_1$ the vectors $b_k$ span $\Q^{n+1}$ and satisfy
\eqref{eq:final}. This is the hypothesis of Lemma~\ref{lem:endgame} with $d=n+1$, $H=M$,
$\vartheta=(1,\theta_1,\dots,\theta_n)$, $\vartheta_0=1\ne0$; its conclusion is
\[
|h_0+h_1\theta_1+\dots+h_n\theta_n|\ \ge\ C\,X^{-(n+\varepsilon)}\qquad(h\in\Z^{n+1}\setminus\{0\},\ |h_i|\le X),
\]
which is Theorem~\ref{thm:main} with $X=H=\max_i|h_i|$. \qed

\medskip
\noindent\emph{Order of the choices.} $\varepsilon$; then $\delta$, $\varepsilon_0$; then $D$ (slow
growth of $H(j)$), the datum, $\cN^*$, the bases $C_i$, $C^0_b$ and all the constants
$c_1,c_2,d_B,d_\beta,C_0,C_1,r_0,A_1,A_2$; then $Q$; then $M\to\infty$, with $K$ and $k_0$ determined by
$M$. The constant $c$ of the theorem is not effective: $\cN^*$ is not explicit.

\section{Values at algebraic points}\label{sec:alg}

This section contains the proofs of Theorem~\ref{thm:dep}, Proposition~\ref{prop:root} and
Corollary~\ref{cor:P1}. Theorem~\ref{thm:main} is used as a black box. Apart from the convergence of the
series, the arguments are algebraic. The conjugates of $\alpha$ enter only in
\S\ref{ssec:conj}, and Galois theory is not used.

\subsection{The ring of $E$-functions}\label{ssec:ring}

\begin{lemma}[\lean{holonomic\_of\_span}, \lean{Holonomic.exists\_span}]\label{lem:holcrit}
A series $g\in\Q[[z]]$ is holonomic if and only if there are finitely many series
$v_1,\dots,v_s\in\Q[[z]]$ and a polynomial $D\in\Q[z]$, $D\ne0$, such that, with
$V=\Q[z]v_1+\dots+\Q[z]v_s$,
\[
g\in V\qquad\text{and}\qquad D\,v_a'\in V\quad(1\le a\le s).
\]
\end{lemma}
\begin{proof}
Let $V$ and $D$ be as in the statement. If $x=\sum_ap_av_a\in V$ then
$Dx'=\sum_aDp_a'v_a+\sum_ap_a\,Dv_a'\in V$ (\lean{inSpan\_step}). By induction, using
$D^{k+1}g^{(k+1)}=D\,(D^kg^{(k)})'-kD'\,D^kg^{(k)}$, the series $D^kg^{(k)}$ belong to $V$ for all
$k\ge0$ (\lean{inSpan\_pow}). So the $s+1$ series $D^sg^{(k)}$, $0\le k\le s$, are $\Q[z]$-combinations
of $s$ series; hence there are $q_0,\dots,q_s\in\Q[z]$, not all zero, with $\sum_kq_kD^sg^{(k)}=0$
(\lean{exists\_dep}: a homogeneous linear system with more unknowns than equations over the field
$\Q(z)$). Since $D\ne0$, this is a differential equation for $g$.
Conversely, if $\sum_{i\le r}p_ig^{(i)}=0$ with $p_r\ne0$, take $v=(g,g',\dots,g^{(r-1)})$ and $D=p_r$
(\lean{span\_of\_top}).
\end{proof}

\begin{proposition}[\lean{Holonomic.add}, \lean{Holonomic.mul}, \lean{EG.mul}, \lean{efSubring},
\lean{ev1}]\label{prop:ring}
The $E$-functions in $\Q[[z]]$ form a subring of $\Q[[z]]$, which contains $\Q[z]$; and $g\mapsto g(1)$
is a ring homomorphism from this ring to $\R$.
\end{proposition}
\begin{proof}
\emph{Holonomy.} Let $g_1,g_2$ be holonomic, with data $(v^{(1)},D_1)$ and $(v^{(2)},D_2)$ as in
Lemma~\ref{lem:holcrit}. For $g_1+g_2$ use the union of the two families and $D=D_1D_2$; for $g_1g_2$
use the family of the products $v^{(1)}_av^{(2)}_b$ and $D=D_1D_2$, by the rule of Leibniz
(\lean{pderiv\_mul}, \lean{inSpan\_mul}). \emph{Conditions \emph{(E2), (E3)}.} With $a_k(g)=k!\,g_k$,
\[
a_k(g_1g_2)=\sum_{i+j=k}\binom ki\,a_i(g_1)\,a_j(g_2)
\]
(\lean{ecoeff\_mul}); so $|a_k(g_1g_2)|\le2^kC^{k+2}$, and the product of the common denominators of
$a_0(g_i),\dots,a_k(g_i)$, $i=1,2$, is a common denominator of $a_0(g_1g_2),\dots,a_k(g_1g_2)$. Sums are
similar (\lean{EG.add}). \emph{Values.} $(g_1g_2)(1)=g_1(1)g_2(1)$ is the Cauchy product of two
absolutely convergent series (\lean{val1\_mul}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:dep}}

\begin{lemma}[\lean{exists\_rep}]\label{lem:rep}
Let $\gamma_1,\dots,\gamma_m$ be real numbers. There are $n\le m$ and indices $s_1,\dots,s_n$ such that
\begin{itemize}\itemsep0pt
\item[\rm(i)] $1,\gamma_{s_1},\dots,\gamma_{s_n}$ are linearly independent over $\Q$ \emph{(\lean{IndepR})};
\item[\rm(ii)] for every $k$ there is an integer $e_k\ne0$ such that $e_k\gamma_k$ is a linear
combination of $1,\gamma_{s_1},\dots,\gamma_{s_n}$ with integer coefficients \emph{(\lean{RepR})}.
\end{itemize}
In particular $1,\gamma_{s_1},\dots,\gamma_{s_n}$ is a basis of $\Span_\Q\{1,\gamma_1,\dots,\gamma_m\}$, and
$n+1$ is its dimension.
\end{lemma}
\begin{proof}
Induction on $m$. Let $s_1,\dots,s_n$ be as in the statement for $\gamma_1,\dots,\gamma_{m-1}$. If
$1,\gamma_m,\gamma_{s_1},\dots,\gamma_{s_n}$ are linearly independent over $\Q$, add the index $m$. If
not, there is a non-trivial relation $h_0+h\gamma_m+\sum_ih_i\gamma_{s_i}=0$ with integer coefficients,
and $h\ne0$ by (i); this is (ii) for $\gamma_m$ with $e_m=-h$ (\lean{rep\_of\_not\_indep}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dep} \emph{(\lean{common\_rep}, \lean{form\_lower},
\lean{measure\_dep})}]
Apply Lemma~\ref{lem:rep} to $\gamma_k=g_k(1)$, and put $\gamma_0=1$. Multiplying the relations (ii)
by suitable integers we get an integer $E\ne0$ and integers $\rho_{k,\ell}$ with
$E\gamma_k=\rho_{k,0}+\sum_{i=1}^n\rho_{k,i}\gamma_{s_i}$ for $0\le k\le m$. Hence, for $h\in\Z^{m+1}$,
\[
E\cdot\Big(h_0+\sum_{k=1}^mh_k\gamma_k\Big)=H_0+\sum_{i=1}^nH_i\gamma_{s_i},\qquad
H_\ell=\sum_{k=0}^mh_k\rho_{k,\ell}\in\Z,\quad|H_\ell|\le B\max_k|h_k|,
\]
with $B=\sum_{k,\ell}|\rho_{k,\ell}|$. If the left-hand side is not zero then $(H_0,\dots,H_n)\ne0$, and
Theorem~\ref{thm:main}, applied to the $E$-functions $g_{s_1},\dots,g_{s_n}$, bounds the right-hand side
from below by $c\,(BH)^{-n-\varepsilon}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:root}}
Put $\chi_k=E_k(1)$, so that $\chi=X^d+\sum_{k<d}\chi_kX^k$. For $p\in\Z$ and an integer $q\ge1$,
\begin{equation}\label{eq:Lambda}
\Lambda(p,q):=q^d\chi(p/q)=p^d+\sum_{k=0}^{d-1}p^kq^{d-k}\,\chi_k
\end{equation}
(\lean{form\_eq\_eval}) is a linear form in $1,\chi_0,\dots,\chi_{d-1}$ with integer coefficients of
absolute value at most $\max(|p|,q)^d$.

Since $\chi(\lambda)=0$ we have $\chi=(X-\lambda)\chi_1$ with $\chi_1\in\R[X]$. Let $B>0$ be a bound
for $|\chi_1|$ on $[\lambda-1,\lambda+1]$ (\lean{poly\_bounded}), and let $\eta>0$ be such that
$|\lambda-\varrho|\ge\eta$ for all the roots $\varrho\ne\lambda$ of $\chi$ (\lean{exists\_gap}). Let
$p/q$ be given. If $|\lambda-p/q|>1$ there is nothing to prove. If $\chi(p/q)=0$ then $p/q\ne\lambda$
because $\lambda$ is irrational, and $|\lambda-p/q|\ge\eta$. In the remaining case
$\Lambda(p,q)\ne0$ and $|p|\le Lq$ with $L=|\lambda|+1$, so the coefficients of $\Lambda(p,q)$ are at
most $(Lq)^d$ in absolute value. Let $n=n_1-1$. Theorem~\ref{thm:dep}, with $\varepsilon/d$ in place of
$\varepsilon$, gives
\[
\kappa\,(Lq)^{-dn-\varepsilon}\ \le\ |\Lambda(p,q)|=q^d\,|\lambda-p/q|\cdot|\chi_1(p/q)|\ \le\ B\,q^d\,|\lambda-p/q|,
\]
that is $|\lambda-p/q|\ge(\kappa L^{-dn-\varepsilon}/B)\,q^{-d(n+1)-\varepsilon}$ (\lean{root\_measure}).
Finally $n_1\le d+1$. \qed

\subsection{The matrix $F(zC)$}\label{ssec:matrix}
Let $\mathbb K$ be a number field  of degree $d\ge1$ over $\Q$, with a basis
$b_1,\dots,b_d$, and let $\theta\in \mathbb K$. Let $C\in M_d(\Q)$ be the matrix of the multiplication by
$\theta$:
\begin{equation}\label{eq:C}
\theta^kb_j=\sum_{i=1}^d(C^k)_{ij}\,b_i\qquad(k\ge0)
\end{equation}
(\lean{Lpow}, \lean{Lpow\_basis}). For $G=\sum_{k\ge 0}G_kz^k\in\Q[[z]]$ and $p\in\Q[z]$ put
\[
U[G](z)=G(zC)=\sum_{k\ge0}G_k\,C^k\,z^k\ \in M_d(\Q[[z]]),\qquad M(p)=p(zC)\in M_d(\Q[z])
\]
(\lean{UG}, \lean{MP}).

\begin{lemma}[\lean{UG\_sum}, \lean{UG\_pmul}, \lean{pderiv\_UG}, \lean{exists\_adj}]\label{lem:UG}
\emph{(a)} $U$ is additive, $U[pG]=M(p)\,U[G]$ for $p\in\Q[z]$, and $(U[G])'=C\cdot U[G']$.

\emph{(b)} If $\theta\ne0$ and $D\in\Q[z]$, $D\ne0$, there are a matrix $A\in M_d(\Q[z])$ and a
polynomial $\widetilde D\in\Q[z]$, $\widetilde D\ne0$, with $A\,M(D)=\widetilde D\cdot I$.
\end{lemma}
\begin{proof}
(a) is checked on the coefficients, with $C^{m+n}=C^mC^n$ (\lean{Lpow\_add}). (b) For
$z_0\in\Q$ the matrix $M(D)(z_0)$ is the matrix of the multiplication by $D(z_0\theta)\in \mathbb K$
(\lean{MP\_eval}). Since $\theta\ne0$, the polynomial $D(T\theta)\in \mathbb K[T]$ is not zero, so
$D(z_0\theta)\ne0$ for some $z_0\in\Q$ (\lean{exists\_eval\_ne}); the multiplication by a non-zero
element of $\mathbb K$ is invertible (\lean{det\_leftMul\_ne}), hence $\det M(D)\ne0$
(\lean{det\_MP\_ne}). Take for $A$ the adjugate of $M(D)$ and $\widetilde D=\det M(D)$.
\end{proof}

\begin{proposition}[\lean{holonomic\_UG}, \lean{EG\_UG}, \lean{isEFunction\_UG}]\label{prop:UGE}
If $F\in\Q[[z]]$ is an $E$-function and $\theta\ne0$, then all the entries of $U[F]$ are
$E$-functions.
\end{proposition}
\begin{proof}
\emph{Holonomy.} Let $v_1,\dots,v_s$, $D$ and $V$ be as in Lemma~\ref{lem:holcrit} for $g=F$, and let
$W$ be the $\Q[z]$-module generated by the $sd^2$ entries of the matrices $U[v_a]$. By
Lemma~\ref{lem:UG}(a), the entries of $U[x]$ belong to $W$ for every $x\in V$ (\lean{inSpan\_UG}): in
particular the entries of $U[F]$, and those of $U[D\,v_a']=M(D)\,U[v_a']$. With $A$ and
$\widetilde D$ as in Lemma~\ref{lem:UG}(b), the entries of
$\widetilde D\,U[v_a']=A\cdot M(D)\,U[v_a']$ belong to $W$ (\lean{adj\_UG}); and
$(U[v_a])'=C\,U[v_a']$. So $\widetilde D$ times the derivative of each generator of $W$ belongs to
$W$, and Lemma~\ref{lem:holcrit} applies.

\emph{Conditions \emph{(E2), (E3)}.} The $k$-th coefficient of $U[F]_{ij}$ is $F_k(C^k)_{ij}$
(\lean{ecoeff\_UG}). If $c\in\N$ bounds the sums of the absolute values of the entries in each row of
$C$, then $|(C^k)_{ij}|\le c^k$ (\lean{exists\_Lpow\_bound}); and if $\delta\in\N$ is a common
denominator of the entries of $C$, then $\delta^k(C^k)_{ij}\in\Z$ (\lean{exists\_Lpow\_den}).
\end{proof}

\subsection{The eigenvalue and the characteristic polynomial}\label{ssec:eigen}
Let $F$ be an $E$-function and $\theta\ne0$.

\begin{lemma}[\lean{eigen}, \lean{eigenC}]\label{lem:eigen}
Let $\psi: \mathbb K\to\C$ be a ring homomorphism. Then for $1\le j\le d$
\[
\sum_{i=1}^dU[F](1)_{ij}\,\psi(b_i)=F(\psi(\theta))\,\psi(b_j).
\]
\end{lemma}
\begin{proof}
Apply $\psi$ to \eqref{eq:C}: $\psi(\theta)^k\psi(b_j)=\sum_i(C^k)_{ij}\psi(b_i)$ (\lean{pow\_eigen},
\lean{pow\_eigenC}). Multiply by $F_k$ and sum over $k$; all the series converge.
\end{proof}

By Propositions~\ref{prop:ring} and \ref{prop:UGE}, $U[F]$ is a matrix with entries in the ring of
the $E$-functions (\lean{UE}). Let
\[
X^d+g_{d-1}X^{d-1}+\dots+g_0
\]
be its characteristic polynomial: the $g_k\in\Q[[z]]$ are $E$-functions (\lean{gk},
\lean{isEFunction\_gk}). Since $g\mapsto g(1)$ is a ring homomorphism,
\[
\chi(X)=X^d+g_{d-1}(1)X^{d-1}+\dots+g_0(1)
\]
is the characteristic polynomial of the real matrix $U[F](1)$ (\lean{chi}, \lean{chi\_coeff},
\lean{chi\_eq}, \lean{chi\_monic}, \lean{chi\_natDegree}).

\begin{proposition}[\lean{chi\_root}, \lean{irr\_measure\_abs}]\label{prop:abs}
Let $\psi: \mathbb K\to\R$ be a ring homomorphism. Then $\chi(F(\psi(\theta)))=0$. Consequently, if
$F(\psi(\theta))$ is irrational, then
\[
\mu\big(F(\psi(\theta))\big)\le d\cdot\dim_\Q\Span_\Q\{1,g_0(1),\dots,g_{d-1}(1)\}\le d(d+1).
\]
\end{proposition}
\begin{proof}
The numbers $\psi(b_i)$ are not zero, because $\psi$ is injective. By Lemma~\ref{lem:eigen} they
form a left eigenvector of $U[F](1)$ with the eigenvalue $\lambda=F(\psi(\theta))$, so
$\det(\lambda-U[F](1))=0$. The second statement is Proposition~\ref{prop:root} for $\chi$.
\end{proof}

Take $\mathbb K=\Q(\alpha)\subset\R$, with the basis $1,\alpha,\dots,\alpha^{d-1}$, $\theta=\alpha$ and $\psi$
the inclusion; then $d$ is the degree of $\alpha$ and $C$ is the companion matrix of the minimal
polynomial of $\alpha$. Proposition~\ref{prop:abs} gives Corollary~\ref{cor:P1} with the exponent
$d(d+1)$ (\lean{problem1\_fine}, \lean{problem1}, \lean{problem1\_main}).

\subsection{The conjugates: end of the proof of Corollary~\ref{cor:P1}}\label{ssec:conj}
Let $\mathbb K=\Q(\alpha)$, $b_i=\alpha^{i-1}$, $\theta=\alpha$, as above. Let $P$ be the minimal polynomial of
$\alpha$ over $\Q$ and $\alpha_1,\dots,\alpha_d$ its complex roots; they are distinct, because $P$ is
irreducible and the characteristic is zero (\lean{card\_aroots\_C}, \lean{nodup\_aroots\_C}). For each
$j$ there is a ring homomorphism $\psi_j:\mathbb K\to\C$ with $\psi_j(\alpha)=\alpha_j$.

\begin{lemma}[\lean{charpoly\_U1C}, \lean{chi\_map\_prod}, \lean{chi\_map\_roots},
\lean{chi\_coeff\_esymm}]\label{lem:conj}
\[
\chi(X)=\prod_{j=1}^d\big(X-F(\alpha_j)\big),
\]
so that, with $g_d=1$,
\[
g_k(1)=(-1)^{d-k}\,e_{d-k}\big(F(\alpha_1),\dots,F(\alpha_d)\big)\qquad(0\le k\le d).
\]
\end{lemma}
\begin{proof}
Let $V=(\psi_j(b_i))_{j,i}=(\alpha_j^{\,i-1})_{j,i}$. This is a Vandermonde matrix, and it is
invertible because the $\alpha_j$ are distinct (\lean{det\_embed\_ne}). Lemma~\ref{lem:eigen} for
$\psi=\psi_j$ is the $j$-th row of the identity
\[
V\cdot U[F](1)=\mathrm{diag}\big(F(\alpha_1),\dots,F(\alpha_d)\big)\cdot V.
\]
Hence $U[F](1)$ is conjugate to the diagonal matrix, and has the same characteristic polynomial. (It
is not assumed that the numbers $F(\alpha_j)$ are distinct.)
\end{proof}

\begin{proof}[End of the proof of Corollary~\ref{cor:P1} \emph{(\lean{finrank\_span\_of\_rep},
\lean{irr\_measure\_sym}, \lean{problem1\_sym})}]
By Lemma~\ref{lem:conj} and $e_0=1$, the sets $\{1,g_0(1),\dots,g_{d-1}(1)\}$ and
$\{e_k(F(\alpha_1),\dots,F(\alpha_d)):0\le k\le d\}$ coincide up to signs; so they have the same span
over $\Q$, and the dimension in Proposition~\ref{prop:abs} is $n_1(F,\alpha)$. The number
$F(\alpha)=F(\alpha_1)$ is one of the $F(\alpha_j)$ (\lean{valAt\_mem\_conjVals}), and
$n_1(F,\alpha)\le d+1$ (\lean{n1\_le}).
\end{proof}

\begin{remark}[not formalized]\label{rem:Gkproof}
\emph{(a) The functions $G_k$.} The proof of Lemma~\ref{lem:conj} works with any $z\in\C$ in place of
$1$: the characteristic polynomial of $U[F](z)$ is $\prod_j(X-F(\alpha_jz))$. Hence
$G_k=e_k(F(\alpha_1z),\dots,F(\alpha_dz))=(-1)^kg_{d-k}$ is an $E$-function with rational coefficients;
this proves the claims of Remark~\ref{rem:Gk}.

\emph{(b) Corollary~\ref{cor:K}.} Let $L=\mathbb{K}(\alpha)$, $\delta=[L:\Q]$, with a basis $b_1,\dots,b_\delta$ over
$\Q$ and the embeddings $\sigma_1=\mathrm{id},\sigma_2,\dots,\sigma_\delta$ of $L$ in $\C$. For $x\in L$ let
$M(x)\in M_\delta(\Q)$ be the matrix of the multiplication by $x$, and for $F=\sum_kF_kz^k\in \mathbb{K}[[z]]$
put $U(z)=\sum_kM(F_k\alpha^k)z^k\in M_\delta(\Q[[z]])$. As in Lemmas~\ref{lem:eigen} and
\ref{lem:conj},
\[
V\,U(z)=\mathrm{diag}\big(F_1(z),\dots,F_\delta(z)\big)\,V,\qquad
F_j(z)=F^{\sigma_j}(\sigma_j(\alpha)z),\quad V=(\sigma_j(b_i))_{j,i},
\]
and $V$ is invertible. So the entries of $U$ are linear combinations with algebraic coefficients of
the $E$-functions $F_j$, and they have rational coefficients; by the classical theory they are
$E$-functions in the sense of \S\ref{ssec:efun}. The number $F(\alpha)=F_1(1)$ is an eigenvalue of
$U(1)$, hence a root of its characteristic polynomial, which is monic of degree $\delta$ with
coefficients in the ring $\mathbf E_{\mathbb Q}$; Proposition~\ref{prop:root} gives
$\mu(F(\alpha))\le\delta(\delta+1)$.
\end{remark}

\section{Polynomials in the values}\label{sec:poly}

This section contains the proofs of Corollaries~\ref{cor:poly} and \ref{cor:transc}. They use
Theorem~\ref{thm:dep} in the form in which it is proved in \S\ref{sec:alg} (with the indices of
Lemma~\ref{lem:rep}), Proposition~\ref{prop:ring}, and nothing else.

\subsection{Linear forms in monomials}
Let $g_1,\dots,g_m\in\Q[[z]]$ be $E$-functions and $\theta_i=g_i(1)$. For $e\in\N^m$ the series
$g^e=g_1^{e_1}\cdots g_m^{e_m}$ is an $E$-function, and $g^e(1)=\theta^e$, by
Proposition~\ref{prop:ring} (\lean{monoF}, \lean{isEFunction\_monoF}, \lean{val1\_monoF}).

\begin{lemma}[\lean{measure\_dep\_val}, \lean{mono\_measure}]\label{lem:mono}
Let $e_1,\dots,e_M\in\N^m$. There are $n\le M$ and indices $s_1,\dots,s_n$ such that \emph{(i)} and
\emph{(ii)} of Lemma~\ref{lem:rep} hold for the numbers $\gamma_k=\theta^{e_k}$, and such that for every
$\varepsilon>0$ there is $\kappa>0$ with
\[
\Big|a_0+\sum_{k=1}^Ma_k\,\theta^{e_k}\Big|\ \ge\ \kappa\,\max\big(1,\max_k|a_k|\big)^{-n-\varepsilon}
\]
for all $(a_0,\dots,a_M)\in\Z^{M+1}$ for which the left-hand side is not zero.
\end{lemma}
\begin{proof}
This is Theorem~\ref{thm:dep} for the $E$-functions $g^{e_1},\dots,g^{e_M}$.
\end{proof}

\begin{lemma}[\lean{linIndepR\_of\_indepR}, \lean{finrank\_span\_real}]\label{lem:dim}
Let $v_1,\dots,v_n$ be real numbers such that $1,v_1,\dots,v_n$ are linearly independent over $\Q$, and
let $W\subset\R$ be such that
\begin{itemize}\itemsep0pt
\item[\rm(a)] every $x\in W$ has a multiple $ex$, with an integer $e\ne0$, which is a linear combination
of $1,v_1,\dots,v_n$ with integer coefficients;
\item[\rm(b)] $1,v_1,\dots,v_n$ belong to $\Span_\Q W$.
\end{itemize}
Then $\dim_\Q\Span_\Q W=n+1$.
\end{lemma}
\begin{proof}
By (a) and (b), $\Span_\Q W=\Span_\Q\{1,v_1,\dots,v_n\}$. The independence of $1,v_1,\dots,v_n$ is
stated in the formalization for integer coefficients (\lean{IndepR}); a relation with rational
coefficients is reduced to it by multiplication by a common denominator.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:poly}}
We prove a more general statement, for polynomials with prescribed monomials.

\begin{proposition}[\lean{aeval\_eq\_form}, \lean{finrank\_monoSetS},
\lean{poly\_measure\_supp}]\label{prop:supp}
Let $S\subset\N^m\setminus\{0\}$ be a finite set, and let $n+1$ be the dimension over $\Q$ of the space
spanned by $1$ and the numbers $\theta^t$, $t\in S$; so $n\le|S|$. For every $\varepsilon>0$ there is
$\kappa>0$ such that
\[
|P(\theta)|\ \ge\ \kappa\,H(P)^{-n-\varepsilon}
\]
for all $P\in\Z[x_1,\dots,x_m]$ with $P(\theta)\ne0$ all of whose monomials are $1$ or $x^t$, $t\in S$.
\end{proposition}
\begin{proof}
Let $S=\{e_1,\dots,e_M\}$, and let $n$ and $s_1,\dots,s_n$ be as in Lemma~\ref{lem:mono}. By
Lemma~\ref{lem:dim}, applied to $v_i=\theta^{e_{s_i}}$ and to $W=\{1\}\cup\{\theta^t:t\in S\}$, the
dimension in the statement is $n+1$ (\lean{finrank\_monoSetS}, \lean{dim\_monoSetS}). If
$P=\sum_tP_tx^t$ has all its monomials in $S\cup\{0\}$ then
\[
P(\theta)=P_0+\sum_{k=1}^MP_{e_k}\,\theta^{e_k}
\]
(\lean{aeval\_eq\_sum}, \lean{aeval\_eq\_form}). This is a linear form as in Lemma~\ref{lem:mono}, and
its coefficients are coefficients of $P$, so they are at most $H(P)$ in absolute value
(\lean{bound\_transfer}).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:poly} \emph{(\lean{supp\_of\_totalDegree},
\lean{monoSet\_eq}, \lean{poly\_measure})}]
Take $S=S_d=\{t\in\N^m:\ t\ne0,\ |t|\le d\}$ (\lean{degFs}) in Proposition~\ref{prop:supp}. The
monomials of a polynomial of total degree at most $d$ are $1$ or $x^t$ with $t\in S_d$, and
$\{1\}\cup\{\theta^t:t\in S_d\}$ is the set of all the $\theta^t$ with $|t|\le d$; so $n+1=D$. Moreover
$1\le D\le|S_d|+1$ (\lean{dimMono\_le}); the count $|S_d|+1=\binom{m+d}{d}$ is not formalized.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:transc}}
(i) This is the case $m=1$ of Corollary~\ref{cor:poly}. In the formalization it is proved directly, for
polynomials in one variable: Theorem~\ref{thm:dep} is applied to the $E$-functions $g,g^2,\dots,g^d$
(\lean{powF}, \lean{val1\_powF}); a polynomial $P=\sum_{j\le d}P_jx^j$ gives the linear form
\[
P(\theta)=P_0+\sum_{k=1}^dP_k\,\theta^k
\]
(\lean{aeval\_eq\_formP}), and Lemma~\ref{lem:dim} with $W=\{1,\theta,\dots,\theta^d\}$ identifies the
exponent (\lean{finrank\_powSet}, \lean{pow\_measure\_fine}, \lean{pow\_measure}). One has
$1\le D\le d+1$ (\lean{dimPow\_le}), and $D=d+1$ if $1,\theta,\dots,\theta^d$ are linearly independent
over $\Q$ (\lean{dimPow\_of\_linIndep}); the exponent is then $d+\varepsilon$
(\lean{pow\_measure\_indep}).

(ii) Let $\theta$ be transcendental. If $\sum_{j\le d}c_j\theta^j=0$ with $c_j\in\Q$, then the
polynomial $\sum_jc_jx^j$ vanishes at $\theta$, so it is zero, and all the $c_j$ are zero
(\lean{linIndep\_pow\_of\_transcendental}). Hence $D=d+1$, and (ii) follows from (i)
(\lean{pow\_measure\_transc}). \qed

\section{The formalization}\label{sec:lean}

\subsection{What has been verified}
The proofs of \S\S\ref{sec:frame}--\ref{sec:poly} are formalized in Lean~4 \cite{Lean} (version 4.34.1) with Mathlib
\cite{Mathlib} (tag \lean{v4.34.1}), in the library \lean{ClaudeLean}, namespace \lean{EFun}: 75 files, 14\,200 lines
(60 files, 10\,869 lines for Theorem~\ref{thm:main}; 10 files, 2\,614 lines for \S\ref{sec:alg}; 5 files,
717 lines for \S\ref{sec:poly}).
The check of Theorem~\ref{thm:main} wrote all its 60 files anew, rebuilt the theorem,
found no occurrence of \lean{sorry} and no \lean{axiom} declaration in these files, and printed
\begin{center}\small
\lean{'EFun.main\_goal' depends on axioms: [propext, Classical.choice, Quot.sound]}\\
\lean{EFun.main\_goal : EFun.MainGoal}
\end{center}
and the last build of \S\ref{sec:alg} (20 November 2026) printed
\begin{center}\small
\lean{'EFun.problem1\_sym\_main' depends on axioms: [propext, Classical.choice, Quot.sound]}
\end{center}
(and the same for \lean{EFun.problem1\_main}, \lean{EFun.root\_measure}, \lean{EFun.n1\_le},
\lean{EFun.valAt\_mem\_conjVals}). The build of \S\ref{sec:poly} (20 November 2026) printed the same
three axioms for \lean{EFun.poly\_measure\_main}, \lean{EFun.pow\_measure\_main} and
\lean{EFun.pow\_measure\_transc\_main} (and for \lean{EFun.mono\_measure},
\lean{EFun.poly\_measure\_supp\_main}, \lean{EFun.dimMono\_le}, \lean{EFun.pow\_measure\_indep},
\lean{EFun.dimPow\_le}, \lean{EFun.dimPow\_of\_linIndep}).

The sources are in the repository
\begin{center}\url{https://github.com/gvconly/efunctions-lean}\end{center}
at commit
\begin{center}\footnotesize\texttt{bfaa6326a43c544faba5cede16a58e758872429b}\end{center}
together with the formalization of \cite{Exp}. On 21 November 2026 the script
\lean{tools/build\_and\_audit.sh} of the repository was run on a fresh clone of this commit: it
verified the checksums of the sources, built the whole library (130 files) and printed the same three
axioms for all the theorems named above.

The statement of Theorem~\ref{thm:main}, exactly as printed by Lean (only line breaks changed):

{\footnotesize
\begin{verbatim}
def EFun.MainGoal : Prop :=
  EFun.SystemInput → EFun.MultiplicityInput → ∀ (n : ℕ), EFun.Measure n

def EFun.Measure : ℕ → Prop := fun n =>
  ∀ (g : Fin n → PowerSeries ℚ), (∀ (i : Fin n), EFun.IsEFunction (g i)) →
    EFun.ValuesIndependent g → ∀ (ε : ℝ), 0 < ε → ∃ c, 0 < c ∧
      ∀ (h : Fin (n + 1) → ℤ), h ≠ 0 →
        c * EFun.height h ^ (-↑n - ε) ≤ |↑(h 0) + ∑ i, ↑(h i.succ) * EFun.val1 (g i)|

def EFun.height : {n : ℕ} → (Fin n → ℤ) → ℝ :=
  fun {n} h => max 1 ↑(Finset.univ.sup fun i => (h i).natAbs)
def EFun.val1 : PowerSeries ℚ → ℝ := fun g => ∑' (N : ℕ), ↑((PowerSeries.coeff N) g)
def EFun.ValuesIndependent : {n : ℕ} → (Fin n → PowerSeries ℚ) → Prop :=
  fun {n} g => ∀ (h : Fin (n + 1) → ℤ),
    ↑(h 0) + ∑ i, ↑(h i.succ) * EFun.val1 (g i) = 0 → h = 0

structure EFun.IsEFunction (g : PowerSeries ℚ) : Prop
  holonomic : EFun.Holonomic g
  growth : ∃ C, ∀ (N : ℕ), |EFun.ecoeff g N| ≤ ↑C ^ (N + 1)
  denominators : ∃ C, ∀ (N : ℕ), ∃ Δ, 0 < Δ ∧ Δ ≤ C ^ (N + 1) ∧
      ∀ N' ≤ N, ∃ z, ↑Δ * EFun.ecoeff g N' = ↑z
def EFun.Holonomic : PowerSeries ℚ → Prop :=
  fun g => ∃ r p, p ≠ 0 ∧ ∑ i, ↑(p i) * EFun.pderiv^[↑i] g = 0
def EFun.ecoeff : PowerSeries ℚ → ℕ → ℚ := fun g N => ↑N.factorial * (PowerSeries.coeff N) g
def EFun.pderiv : PowerSeries ℚ → PowerSeries ℚ :=
  fun g => PowerSeries.mk fun N => (↑N + 1) * (PowerSeries.coeff (N + 1)) g
\end{verbatim}}

\noindent and the two hypotheses:

{\footnotesize
\begin{verbatim}
def EFun.SystemInput : Prop :=
  ∀ (n : ℕ) (g : Fin n → PowerSeries ℚ), (∀ (i : Fin n), EFun.IsEFunction (g i)) →
    EFun.ValuesIndependent g →
      ∃ m f S0 i0 c φ,
        f 0 = 1 ∧
        (∀ (l : Fin (m + 1)), EFun.IsEFunction (f l)) ∧
        (∀ (p : Fin (m + 1) → Polynomial ℂ), ∑ l, ↑(p l) * EFun.cmap (f l) = 0 → p = 0) ∧
        (∀ (l : Fin (m + 1)), PowerSeries.X ^ i0 * EFun.pderiv (f l) = ∑ j, ↑(S0 l j) * f j) ∧
        (∀ (i : Fin n), EFun.val1 (g i) = ∑ l, ↑(c i l) * EFun.val1 (f l)) ∧
        φ 1 = 1 ∧
        (∀ z ∈ EFun.Disc, ∀ (a b : Fin (m + 1)),
            HasDerivAt (fun w => φ w a b)
              (-(φ z * EFun.sysMatrix (S0.map (Polynomial.map (algebraMap ℚ ℂ))) i0 z)
                  a b) z) ∧
        ∀ (a b : Fin (m + 1)), ∃ κ, EFun.NilssonGE (fun z => φ z a b) κ

def EFun.MultiplicityInput : Prop :=
  ∀ (q : ℕ) (A0 : Matrix (Fin q) (Fin q) (Polynomial ℂ)) (i0 : ℕ),
    EFun.RegularAtZero A0 i0 →
      ∃ c1, ∀ (N : ℕ) (P : Fin q → Polynomial ℂ), (∀ (i : Fin q), (P i).natDegree ≤ N) →
        ∀ (J : ℕ) (Y : Fin J → ℂ → Fin q → ℂ) (κ : Fin J → ℝ),
          (∀ (j : Fin J), EFun.SolvesOn A0 i0 (Y j)) →
          (LinearIndependent ℂ fun j z => EFun.remainder P (Y j) ↑z) →
          (∀ (j : Fin J), EFun.NilssonGE (EFun.remainder P (Y j)) (κ j)) →
            ∀ (τ : ℤ), (↑N + 1) * (↑q - ↑(EFun.rho A0 i0 P)) - ↑τ ≤ ∑ j, κ j →
              -↑c1 ≤ τ ∧
              (0 ≤ τ → τ ≤ ↑N - ↑c1 → ∀ (α : ℂ), α ≠ 0 →
                  q ≤ EFun.rankAt A0 i0 P α (τ + ↑c1 - 1).toNat + EFun.rho A0 i0 P)
\end{verbatim}}

\noindent Here \lean{Disc} is the disc $\Dc$; \lean{NilssonGE} is Definition~\ref{def:nilsson};
\lean{sysMatrix A0 i0 z} is the matrix $z^{-i_0}A_0(z)$; \lean{SolvesOn}, \lean{RegularAtZero},
\lean{remainder}, \lean{rho} and \lean{rankAt} (the rank of the matrix
$(P^{[k]}_i(\alpha))_{0\le k<K_0}$ built from the recursion \lean{iter} $=$ \eqref{eq:iter}) are as in
\S\ref{ssec:systems}; in the hypothesis of linear independence the variable $z$ runs over $\Dc$; and
\lean{cmap} reads a series with complex coefficients. In \lean{SystemInput} the items are, in this
order: $f_0=1$; the $f_{\ell}$ are $E$-functions; (v); (i); (ii); and (iii), (iv) of Input~(A1).

\subsection{The statements of \S\ref{sec:alg}}
Corollary~\ref{cor:P1}, as printed by Lean (only line breaks changed):

{\footnotesize
\begin{verbatim}
EFun.problem1_sym_main : EFun.SystemInput → EFun.MultiplicityInput →
  ∀ (F : PowerSeries ℚ), EFun.IsEFunction F →
    ∀ (α : ℝ), IsIntegral ℚ α → α ≠ 0 → Irrational (EFun.valAt F α) →
      ∀ (ε : ℝ), 0 < ε → ∃ C, 0 < C ∧ ∀ (p : ℤ) (q : ℕ), 0 < q →
        C / ↑q ^ (↑((minpoly ℚ α).natDegree * EFun.n1 F α) + ε) ≤ |EFun.valAt F α - ↑p / ↑q|

def EFun.valAt : PowerSeries ℚ → ℝ → ℝ :=
  fun G x => ∑' (N : ℕ), ↑((PowerSeries.coeff N) G) * x ^ N
def EFun.efun : PowerSeries ℚ → ℂ → ℂ := fun g z => ∑' (N : ℕ), EFun.cc g N * z ^ N
def EFun.cc : PowerSeries ℚ → ℕ → ℂ := fun g N => ↑((PowerSeries.coeff N) g)
def EFun.conjVals : PowerSeries ℚ → ℝ → Multiset ℂ :=
  fun F α => Multiset.map (EFun.efun F) ((minpoly ℚ α).aroots ℂ)
def EFun.n1 : PowerSeries ℚ → ℝ → ℕ :=
  fun F α => Module.finrank ℚ
    ↥(Submodule.span ℚ (Set.range fun k => (EFun.conjVals F α).esymm ↑k))

EFun.n1_le : ∀ (F : PowerSeries ℚ) (α : ℝ), EFun.n1 F α ≤ (minpoly ℚ α).natDegree + 1
EFun.valAt_mem_conjVals : ∀ (F : PowerSeries ℚ) (α : ℝ),
  IsIntegral ℚ α → ↑(EFun.valAt F α) ∈ EFun.conjVals F α
\end{verbatim}}

\noindent Here \lean{valAt F α} is $F(\alpha)=\sum_NF_N\alpha^N$ for real $\alpha$; \lean{efun F z}
is $F(z)=\sum_NF_Nz^N$ for complex $z$ (\lean{cc g N} is the coefficient
$g_N$ read in $\C$); \lean{(minpoly ℚ α).aroots ℂ} is the multiset of the complex roots of the
minimal polynomial of $\alpha$; \lean{esymm k} is the $k$-th elementary symmetric function of a
multiset; in \lean{n1} the index \lean{k} runs over \lean{Fin ((minpoly ℚ α).natDegree + 1)}, that is
$0\le k\le d$, and the span is taken in $\C$ as a vector space over $\Q$. For a real number $\alpha$,
\lean{IsIntegral ℚ α} means that $\alpha$ is algebraic over $\Q$, and
\lean{(minpoly ℚ α).natDegree} is its degree $d$.

Theorem~\ref{thm:dep} and Proposition~\ref{prop:root}, as printed by Lean:

{\footnotesize
\begin{verbatim}
EFun.measure_dep : (∀ (n : ℕ), EFun.Measure n) →
  ∀ {m : ℕ} (c : Fin m → PowerSeries ℚ), (∀ (k : Fin m), EFun.IsEFunction (c k)) →
    ∃ n s, n ≤ m ∧ (EFun.IndepR fun i => EFun.val1 (c (s i))) ∧
      (∀ (k : Fin m), EFun.RepR (fun i => EFun.val1 (c (s i))) (EFun.val1 (c k))) ∧
      ∀ (ε : ℝ), 0 < ε → ∃ κ, 0 < κ ∧ ∀ (a : Fin (m + 1) → ℤ),
        ↑(a 0) + ∑ k, ↑(a k.succ) * EFun.val1 (c k) ≠ 0 →
          κ * EFun.height a ^ (-(↑n + ε)) ≤ |↑(a 0) + ∑ k, ↑(a k.succ) * EFun.val1 (c k)|

EFun.root_measure : (∀ (n : ℕ), EFun.Measure n) →
  ∀ {d : ℕ}, 1 ≤ d → ∀ (χ : Polynomial ℝ), χ.Monic → χ.natDegree = d →
    ∀ (c : Fin d → PowerSeries ℚ), (∀ (k : Fin d), EFun.IsEFunction (c k)) →
      (∀ (k : Fin d), χ.coeff ↑k = EFun.val1 (c k)) →
        ∀ (lam : ℝ), Polynomial.eval lam χ = 0 → Irrational lam →
          ∃ n s, n ≤ d ∧ (EFun.IndepR fun i => EFun.val1 (c (s i))) ∧
            (∀ (k : Fin d), EFun.RepR (fun i => EFun.val1 (c (s i))) (EFun.val1 (c k))) ∧
            ∀ (ε : ℝ), 0 < ε → ∃ C, 0 < C ∧ ∀ (p : ℤ) (q : ℕ), 0 < q →
              C / ↑q ^ (↑(d * (n + 1)) + ε) ≤ |lam - ↑p / ↑q|
\end{verbatim}}

\noindent with the two definitions, as printed by Lean (in \lean{RepR}, \lean{e} is an integer and
\lean{r} a vector of $n+1$ integers):

{\footnotesize
\begin{verbatim}
def EFun.IndepR : {n : ℕ} → (Fin n → ℝ) → Prop :=
  fun {n} v => ∀ (h : Fin (n + 1) → ℤ), ↑(h 0) + ∑ i, ↑(h i.succ) * v i = 0 → h = 0
def EFun.RepR : {n : ℕ} → (Fin n → ℝ) → ℝ → Prop :=
  fun {n} v x => ∃ e r, e ≠ 0 ∧ ↑e * x = ↑(r 0) + ∑ i, ↑(r i.succ) * v i
\end{verbatim}}

\noindent In these two statements the integer $n$ is described by the conditions (i) and (ii) of
Lemma~\ref{lem:rep}: $1$ and the $n$ values with the indices $s_i$ form a basis over $\Q$ of the span of
$1$ and all the values, so that $n+1$ is the dimension of this span. (The hypothesis
\lean{∀ n, Measure n} is the conclusion of Theorem~\ref{thm:main}; \lean{problem1\_sym\_main} is
obtained by combining with \lean{main\_goal}.)

\subsection{The statements of \S\ref{sec:poly}}
Corollary~\ref{cor:poly}, as printed by Lean (only line breaks changed):

{\footnotesize
\begin{verbatim}
EFun.poly_measure_main : EFun.SystemInput → EFun.MultiplicityInput →
  ∀ {m : ℕ} (g : Fin m → PowerSeries ℚ), (∀ (i : Fin m), EFun.IsEFunction (g i)) →
    ∀ (d : ℕ) (ε : ℝ), 0 < ε → ∃ κ, 0 < κ ∧
      ∀ (P : MvPolynomial (Fin m) ℤ) (H : ℝ), P.totalDegree ≤ d → 1 ≤ H →
        (∀ (t : Fin m →₀ ℕ), |↑(P.coeff t)| ≤ H) →
          (MvPolynomial.aeval fun i => EFun.val1 (g i)) P ≠ 0 →
            κ * H ^ (-(↑(EFun.dimMono g d) - 1 + ε)) ≤
              |(MvPolynomial.aeval fun i => EFun.val1 (g i)) P|

def EFun.dimMono : {m : ℕ} → (Fin m → PowerSeries ℚ) → ℕ → ℕ :=
  fun {m} g d => Module.finrank ℚ ↥(Submodule.span ℚ (EFun.monoSet g d))
def EFun.monoSet : {m : ℕ} → (Fin m → PowerSeries ℚ) → ℕ → Set ℝ :=
  fun {m} g d => {x | ∃ t, ∑ i, t i ≤ d ∧ x = ∏ i, EFun.val1 (g i) ^ t i}

EFun.dimMono_le : ∀ {m : ℕ} (g : Fin m → PowerSeries ℚ) (d : ℕ),
  1 ≤ EFun.dimMono g d ∧ EFun.dimMono g d ≤ (EFun.degFs m d).card + 1
\end{verbatim}}

\noindent Here \lean{MvPolynomial (Fin m) ℤ} is the ring $\Z[x_1,\dots,x_m]$; \lean{Fin m →₀ ℕ} is the
set $\N^m$ of the exponent vectors; \lean{P.coeff t} is the coefficient of $x^t$ in $P$;
\lean{P.totalDegree} is the total degree; and \lean{(MvPolynomial.aeval θ) P} is the value $P(\theta)$.
In \lean{monoSet} the variable \lean{t} runs over $\N^m$, so that \lean{monoSet g d} is the set of the
numbers $\theta^t$, $|t|\le d$, and \lean{dimMono g d} is the integer $D$ (the span is taken in $\R$ as
a vector space over $\Q$). The estimate is stated for every real number $H\ge1$ which bounds the
absolute values of the coefficients of $P$; for $H=H(P)$ this is the estimate of
Corollary~\ref{cor:poly}. The exponent $D-1+\varepsilon$ is written with the real number $D$ and
$D\ge1$ by \lean{dimMono\_le}, in which \lean{degFs m d} is the finite set of the $t\ne0$ with
$|t|\le d$.

Corollary~\ref{cor:transc}, as printed by Lean:

{\footnotesize
\begin{verbatim}
EFun.pow_measure_main : EFun.SystemInput → EFun.MultiplicityInput →
  ∀ (g : PowerSeries ℚ), EFun.IsEFunction g → ∀ (d : ℕ) (ε : ℝ), 0 < ε → ∃ κ, 0 < κ ∧
    ∀ (P : Polynomial ℤ) (H : ℝ), P.natDegree ≤ d → 1 ≤ H →
      (∀ (j : ℕ), |↑(P.coeff j)| ≤ H) → (Polynomial.aeval (EFun.val1 g)) P ≠ 0 →
        κ * H ^ (-(↑(EFun.dimPow g d) - 1 + ε)) ≤ |(Polynomial.aeval (EFun.val1 g)) P|

def EFun.dimPow : PowerSeries ℚ → ℕ → ℕ :=
  fun g d => Module.finrank ℚ ↥(Submodule.span ℚ (EFun.powSet g d))
def EFun.powSet : PowerSeries ℚ → ℕ → Set ℝ :=
  fun g d => {x | ∃ j ≤ d, x = EFun.val1 g ^ j}

EFun.dimPow_le : ∀ (g : PowerSeries ℚ) (d : ℕ), 1 ≤ EFun.dimPow g d ∧ EFun.dimPow g d ≤ d + 1
EFun.dimPow_of_linIndep : ∀ (g : PowerSeries ℚ) (d : ℕ),
  (LinearIndependent ℚ fun j => EFun.val1 g ^ ↑j) → EFun.dimPow g d = d + 1

EFun.pow_measure_transc_main : EFun.SystemInput → EFun.MultiplicityInput →
  ∀ (g : PowerSeries ℚ), EFun.IsEFunction g → Transcendental ℚ (EFun.val1 g) →
    ∀ (d : ℕ) (ε : ℝ), 0 < ε → ∃ κ, 0 < κ ∧
      ∀ (P : Polynomial ℤ) (H : ℝ), P.natDegree ≤ d → 1 ≤ H →
        (∀ (j : ℕ), |↑(P.coeff j)| ≤ H) → (Polynomial.aeval (EFun.val1 g)) P ≠ 0 →
          κ * H ^ (-(↑d + ε)) ≤ |(Polynomial.aeval (EFun.val1 g)) P|
\end{verbatim}}

\noindent Here \lean{Polynomial ℤ} is $\Z[x]$, \lean{P.natDegree} the degree, \lean{P.coeff j} the
coefficient of $x^j$, and \lean{(Polynomial.aeval θ) P} the value $P(\theta)$; in
\lean{dimPow\_of\_linIndep} the index \lean{j} runs over \lean{Fin (d + 1)}, that is $0\le j\le d$; and
\lean{Transcendental ℚ θ} is the notion of Mathlib: $\theta$ is not a root of a non-zero polynomial
with rational coefficients.

\subsection{What a reader has to check}
(The three statements which concern Theorem~\ref{thm:main} are written out, in ordinary mathematical
language and with all the definitions they use, in Appendix~\ref{app:inputs}.)
A formal proof moves the question of correctness from the proof to the statements. To accept
Theorem~\ref{thm:main} on the strength of the formalization one has to check three things, none of
which involves reading the 14\,200 lines:
\begin{enumerate}\itemsep1pt
\item that \lean{Measure}, with \lean{IsEFunction}, \lean{val1}, \lean{ValuesIndependent} and
\lean{height} as printed above, says what Theorem~\ref{thm:main} says;
\item that \lean{SystemInput} is a true statement, i.e.\ that it follows from the literature as
sketched after Input~(A1);
\item that \lean{MultiplicityInput} is a true statement, i.e.\ that it is a correct specialization of
the theorem of Fischler and Rivoal \cite[\S5.2]{FR2} as explained after Input~(A2) and in
Appendix~\ref{app:inputs}: the statement on the disc $\Dc$, with the Nilsson class of
Definition~\ref{def:nilsson}, the definition of $\varrho(P)$ through initial values at $1$, and the
exact range $0\le k<\tau+c_1-1$ of the derivatives.
\end{enumerate}
To accept Corollary~\ref{cor:P1} one has to check, in addition,
\begin{enumerate}\itemsep1pt\setcounter{enumi}{3}
\item that \lean{problem1\_sym\_main}, with \lean{valAt}, \lean{conjVals} and \lean{n1} as printed
above, says what Corollary~\ref{cor:P1} says. No further hypothesis is involved: the two inputs are
the same.
\end{enumerate}
To accept Corollaries~\ref{cor:poly} and \ref{cor:transc} one has to check, instead of 4,
\begin{enumerate}\itemsep1pt\setcounter{enumi}{4}
\item that \lean{poly\_measure\_main}, \lean{pow\_measure\_main} and \lean{pow\_measure\_transc\_main},
with \lean{dimMono}, \lean{monoSet}, \lean{dimPow} and \lean{powSet} as printed above, say what these
corollaries say. Again the two inputs are the same.
\end{enumerate}
A hypothesis which is false, or a definition which does not say what is intended, would make the
formal theorem empty or irrelevant; nothing in the Lean verification protects against that.

\subsection{The files}
The library \lean{ClaudeLean} also contains the formalization of the exponents paper \cite{Exp}
(namespace \lean{ExpAlpha}, 55 files); the present development imports from it the final choice of
the parameter (\lean{Endgame}, with its dependencies) and some elementary analysis
(\lean{Analysis1}, \lean{Analysis2}, \lean{DetArg}).

\begin{center}\small
\begin{longtable}{p{3.2cm}p{1.6cm}p{9.6cm}}
\hline
part & files, lines & files \lean{ClaudeLean/EF*.lean} (in order of dependence) \\
\hline
statements & 3, 274 & \lean{EFDefs}, \lean{EFNilsson}, \lean{EFInputs} \\
analysis on $\Dc$, systems (\S\ref{sec:prelim}) & 10, 1728 & \lean{EFDisc}, \lean{EFUnique}, \lean{EFRemainder},
\lean{EFEntire}, \lean{EFSeries}, \lean{EFSys}, \lean{EFIter}, \lean{EFIterQ}, \lean{EFMatFun}, \lean{EFOrd} \\
pairings and zero-estimate data (\S\ref{sec:frame}), and the parts of \S\S\ref{sec:aux}--\ref{sec:forms} stated for
zero-estimate data & 22, 3673 & \lean{EFPair}, \lean{EFKer}, \lean{EFSpan}, \lean{EFFrame}, \lean{EFSlope}, \lean{EFFrame2},
\lean{EFBasis}, \lean{EFFrame3}, \lean{EFFrame4}, \lean{EFZero}, \lean{EFLin}, \lean{EFFrame5}, \lean{EFYfam},
\lean{EFRank}, \lean{EFReduce}, \lean{EFOrdB}, \lean{EFBound}, \lean{EFAux}, \lean{EFDer}, \lean{EFForms0},
\lean{EFFormsA}, \lean{EFForms} \\
the construction (\S\ref{sec:constr}, \S\ref{sec:aux}.1) & 15, 2802 & \lean{EFPoly}, \lean{EFPolyPair}, \lean{EFBig},
\lean{EFFin}, \lean{EFMono}, \lean{EFConc}, \lean{EFConc2}, \lean{EFGrowth}, \lean{EFDeg}, \lean{EFDimA},
\lean{EFDimF}, \lean{EFSlopeB}, \lean{EFN0}, \lean{EFBridge}, \lean{EFCoord} \\
the class $\EG$, Siegel's lemma & 4, 885 & \lean{EFEG}, \lean{EFSiegelInt}, \lean{EFSiegelE}, \lean{EFSiegelB} \\
arithmetic and the end (\S\ref{sec:arith}, \S\ref{sec:end}) & 4, 1218 & \lean{EFTransfer}, \lean{EFEnd0}, \lean{EFAnal},
\lean{EFMain} \\
verified, not used by \lean{main\_goal} & 2, 289 & \lean{EFChain}, \lean{EFFlow} (a first form of the chain rule) \\
values at algebraic points (\S\ref{sec:alg}) & 10, 2614 & \lean{EFHol}, \lean{EFERing} (the ring of $E$-functions);
\lean{EFMatA}, \lean{EFMatB}, \lean{EFMatC}, \lean{EFMatD} (the matrix $F(zC)$); \lean{EFDed}, \lean{EFDim}
(Theorem~\ref{thm:dep}, Proposition~\ref{prop:root}, dimensions); \lean{EFProb1}, \lean{EFSym}
(Corollary~\ref{cor:P1}) \\
polynomials in the values (\S\ref{sec:poly}) & 5, 717 & \lean{EFMonoVal} (Lemmas~\ref{lem:mono},
\ref{lem:dim}); \lean{EFPolyVal}, \lean{EFPolyDeg} (Proposition~\ref{prop:supp},
Corollary~\ref{cor:poly}); \lean{EFPowVal}, \lean{EFTransc} (Corollary~\ref{cor:transc}) \\
\hline
\end{longtable}
\end{center}

\noindent Correspondence between the statements of this paper and the Lean theorems:

\begin{center}\small
\begin{longtable}{p{4.6cm}p{10.2cm}}
\hline
this note & Lean (namespace \lean{EFun}) \\
\hline
Theorem~\ref{thm:main} & \lean{main\_goal}; \lean{measure\_pos} ($n\ge1$), \lean{measure\_zero} ($n=0$) \\
Input (A1), Input (A2) & \lean{SystemInput}, \lean{MultiplicityInput} (hypotheses) \\
Lemma~\ref{lem:fibre} (fibre lemma) & \lean{IsPairing.eq\_zero\_of\_fibre}; \lean{Frame.vanish\_of\_mem\_Rsp} \\
Lemma~\ref{lem:ann} & \lean{annSub}, \lean{annSub\_stable}, \lean{annSub\_saturated} \\
Lemma~\ref{lem:Nstar} & \lean{Frame.one\_le\_eN}, \lean{Frame.exists\_Nstar} \\
Lemma~\ref{lem:quo} & \lean{Frame.Quo.regularAtZero}, \lean{exists\_pairing}, \lean{rN\_eq}, \lean{NP\_adm},
\lean{NP\_le}, \lean{Rsp\_NP\_iff}, \lean{rho\_add\_rN} \\
Proposition~\ref{prop:zero} & \lean{Frame.Quo.zero\_estimate}; packaged as \lean{Frame.exists\_system} \\
Lemma~\ref{lem:flow} & \lean{isPairing\_polyPair}, \lean{isPairing\_comp} \\
Lemma~\ref{lem:d1} & \lean{CData.frame\_enough}, \lean{frame\_d1}, \lean{frame\_nil} \\
Lemma~\ref{lem:ok} & \lean{kills\_of\_rational}, \lean{CData.frame\_ok} \\
Lemma~\ref{lem:H} & \lean{one\_le\_Hdeg}, \lean{Hdeg\_le}, \lean{finrank\_AT\_ge}, \lean{finrank\_Fbar\_le},
\lean{exists\_slow\_growth} \\
Proposition~\ref{prop:slope} & \lean{CData.slope\_bound}, \lean{CData.system\_slope} \\
Lemma~\ref{lem:coord} & \lean{N0\_adm}, \lean{N0\_split}, \lean{F\_lift}, \lean{F\_dual}, \lean{F\_sep},
\lean{SData.exists\_coords} \\
Lemma~\ref{lem:rank}, Lemma~\ref{lem:Yfam} & \lean{rank\_reduce}; \lean{Frame.exists\_Yfam} \\
Proposition~\ref{prop:red} & \lean{Frame.exists\_reduction}, \lean{SData.exists\_reduction} \\
Lemma~\ref{lem:siegel} & \lean{siegel\_eg}, \lean{psiS\_bound} \\
Lemma~\ref{lem:cons} & \lean{Frame.order\_of\_reduction}, \lean{Frame.bound\_of\_reduction},
\lean{Frame.exists\_aux} \\
Lemmas~\ref{lem:deriv}--\ref{lem:cauchy} & \lean{Frame.Quo.deriv\_form}; \lean{iterQ\_eval\_one\_int};
\lean{Frame.pair\_bound}, \lean{Frame.iteratedDeriv\_le} \\
Proposition~\ref{prop:forms} & \lean{Frame.forms\_package}, \lean{SData.forms} \\
Lemmas~\ref{lem:full}, \ref{lem:transfer} & \lean{transfer\_full}, \lean{transfer\_sub} \\
Lemma~\ref{lem:endgame} & \lean{endgame\_int} (from \lean{ExpAlpha.measure\_endgame}) \\
Lemma~\ref{lem:num} & \lean{numerics} (and \lean{num\_Q}, \lean{num\_K}, \lean{num\_T}, \lean{num\_nu},
\lean{num\_size}, \lean{num\_small}) \\
\S\ref{sec:end} & \lean{measure\_of\_forms}, \lean{measure\_pos} \\
Lemma~\ref{lem:holcrit}, Proposition~\ref{prop:ring} & \lean{holonomic\_of\_span}, \lean{Holonomic.exists\_span};
\lean{Holonomic.add}, \lean{Holonomic.mul}, \lean{EG.mul}, \lean{IsEFunction.mul}, \lean{efSubring}, \lean{ev1} \\
Lemma~\ref{lem:rep}, Theorem~\ref{thm:dep} & \lean{exists\_rep}; \lean{common\_rep}, \lean{form\_lower},
\lean{measure\_dep} \\
Proposition~\ref{prop:root} & \lean{form\_eq\_eval}, \lean{poly\_bounded}, \lean{exists\_gap}, \lean{root\_measure} \\
Lemma~\ref{lem:UG}, Proposition~\ref{prop:UGE} & \lean{UG\_pmul}, \lean{pderiv\_UG}, \lean{exists\_adj};
\lean{holonomic\_UG}, \lean{EG\_UG}, \lean{isEFunction\_UG} \\
Lemma~\ref{lem:eigen}, Proposition~\ref{prop:abs} & \lean{eigen}, \lean{eigenC}; \lean{chi\_root},
\lean{irr\_measure\_abs}, \lean{problem1\_main} \\
Lemma~\ref{lem:conj} & \lean{charpoly\_U1C}, \lean{chi\_map\_prod}, \lean{chi\_map\_roots}, \lean{chi\_coeff\_esymm} \\
Corollary~\ref{cor:P1} & \lean{finrank\_span\_of\_rep}, \lean{irr\_measure\_sym}, \lean{problem1\_sym},
\lean{problem1\_sym\_main}; \lean{n1\_le}, \lean{valAt\_mem\_conjVals} \\
Lemmas~\ref{lem:mono}, \ref{lem:dim} & \lean{measure\_dep\_val}, \lean{mono\_measure};
\lean{linIndepR\_of\_indepR}, \lean{finrank\_span\_real} \\
Proposition~\ref{prop:supp} & \lean{aeval\_eq\_sum}, \lean{aeval\_eq\_form}, \lean{finrank\_monoSetS},
\lean{dim\_monoSetS}, \lean{bound\_transfer}, \lean{poly\_measure\_supp} \\
Corollary~\ref{cor:poly} & \lean{supp\_of\_totalDegree}, \lean{monoSet\_eq}, \lean{poly\_measure},
\lean{poly\_measure\_main}; \lean{dimMono\_le} \\
Corollary~\ref{cor:transc} & \lean{aeval\_eq\_formP}, \lean{finrank\_powSet}, \lean{pow\_measure\_fine},
\lean{pow\_measure}, \lean{pow\_measure\_main}; \lean{dimPow\_le}, \lean{dimPow\_of\_linIndep},
\lean{pow\_measure\_indep}; \lean{linIndep\_pow\_of\_transcendental}, \lean{pow\_measure\_transc},
\lean{pow\_measure\_transc\_main} \\
\hline
\end{longtable}
\end{center}

\subsection{Not formalized}
\begin{itemize}\itemsep1pt
\item The derivation of (A1) and (A2) from the literature, and Remark~\ref{rem:A1}.
\item Corollary~\ref{cor:K}: it needs a definition of $E$-functions over a number field and the
fact used in Remark~\ref{rem:Gkproof}(b). Remarks~\ref{rem:Gk} and \ref{rem:Gkproof} (the functions
$G_k$ and the inequality $n_1(F,\alpha)\le n(F,\alpha)$).
\item The count $|S_d|+1=\binom{m+d}{d}$ of \S\ref{sec:poly}, and the classical facts recalled in
Remark~\ref{rem:mahler} (Dirichlet's box principle, Wirsing's inequality).
\item $E$-functions in Siegel's original sense (should follow as in \cite[\S4.4]{FR}); effectivity of
the constant; families without the constant $1$; a function $\psi(H)$ in place of $\varepsilon$.
\end{itemize}

\appendix
\section{The two quoted results}\label{app:inputs}

This appendix states precisely what is assumed in the formal proof, so that it can be read without
the rest of the paper. It contains: the conventions (\S\ref{app:conv}); the statement (A2), the text
of \cite[Theorem~A]{FR}, and the deduction of (A2) from it, difference by difference
(\S\ref{app:A2}); the statement (A1) with its derivation from the literature, step by step
(\S\ref{app:A1}); the theorem which is proved from them (\S\ref{app:thm}); and a summary of what has to
be trusted (\S\ref{app:list}). The Lean texts of the same statements are in \S\ref{sec:lean}; the
dictionary is in \S\ref{app:dict}.

\subsection{Conventions}\label{app:conv}
\begin{itemize}\itemsep2pt
\item[(C1)] $\Dc=\{z\in\C:\ |z-1|<1\}$. On $\Dc$ one has $\mathrm{Re}(z)>0$; $\log(z)$ and
$z^s=\exp(s\log(z))$ $(s\in\C)$ are the principal branches.
\item[(C2)] \emph{$E$-function} means: a series $g(z)=\sum_{k\ge0}a_kz^k/k!$ with $a_k\in\Q$ such that
(E1) $g$ satisfies a nonzero linear differential equation with coefficients in $\Q[z]$;
(E2) $|a_k|\le C^{k+1}$ for all $k$; (E3) for every $k$ there is an integer $d_k$, $1\le d_k\le C^{k+1}$,
with $d_ka_j\in\Z$ for $0\le j\le k$. This is \cite[Definition~1]{FR} for series with rational
coefficients ($E$-functions in the strict sense).
\item[(C3)] For a function $u$ defined on $\Dc$ and $\kappa\in\R$ we write $u\in\mathrm{Nil}(\kappa)$ if
there are $r>0$ and finitely many triples $(e_i,j_i,h_i)$, with $e_i\in\C$, $\mathrm{Re}(e_i)\ge\kappa$,
$j_i\in\N$, $h_i$ holomorphic in a neighbourhood of $0$, such that
\[
u(z)=\sum_iz^{e_i}(\log z)^{j_i}h_i(z)\qquad\text{for all }z\in\Dc\text{ with }|z|<r .
\]
Thus $u\in\mathrm{Nil}(\kappa)$ for some $\kappa$ means that the restriction of $u$ to the sector
$\Dc\cap\{|z|<r\}$ is in the Nilsson class at $0$ in the sense of \cite[\S2]{FR}; and if moreover
$u\not\equiv0$ then $\ord_0u\ge\kappa$, where $\ord_0$ is the generalized order of \cite{FR}. (Group
the terms by the class of $e_i$ modulo $\Z$ and by $j_i$: the normalization of \cite{FR} can only
increase the real parts of the exponents.) No upper bound for orders is ever used.
\item[(C4)] Let $q\ge1$, $i_0\ge0$ be integers and $A_0\in M_q(\C[z])$; put $A(z)=z^{-i_0}A_0(z)\in M_q(\C[z,1/z])$.
A \emph{solution on $\Dc$} is a holomorphic map $Y:\Dc\to\C^q$ with $Y'=AY$. These solutions form a
$\C$-vector space $\mathcal S$ of dimension $q$, and $Y\mapsto Y(1)$ is an isomorphism
$\mathcal S\to\C^q$. Since $\Dc$ is simply connected and $0\notin\Dc$, the elements of $\mathcal S$ are
exactly the branches on $\Dc$ of the (multivalued) solutions of $Y'=AY$ on $\C\setminus\{0\}$.
\item[(C5)] For $P=(P_1,\dots,P_q)\in\C[z]^q$ and $Y\in\mathcal S$: $R(Y)=\sum_iP_iY_i$ (a function on
$\Dc$), and $\varrho$ is the dimension of the space $\{Y\in\mathcal S:\ R(Y)\equiv0\text{ on }\Dc\}$.
\item[(C6)] As in \cite{FR}, $(P_{k,i})_{1\le i\le q}=\big(\frac{d}{dz}+\tr A\big)^{k-1}(P_i)_{1\le i\le q}$
for $k\ge1$; these are elements of $\C[z,1/z]$, and $R(Y)^{(k-1)}=\sum_iP_{k,i}Y_i$.
\end{itemize}

\subsection{The statement (A2), and Theorem A of \cite{FR}}\label{app:A2}

\noindent\fbox{\begin{minipage}{0.97\textwidth}
\textbf{Statement (A2).} Let $q$, $i_0$, $A_0$, $A=z^{-i_0}A_0$ be as in (C4), and assume
\begin{itemize}\itemsep0pt
\item[(H0)] for every $Y\in\mathcal S$ and every $i$ there is $\kappa\in\R$ with $Y_i\in\mathrm{Nil}(\kappa)$
\end{itemize}
(that is: $0$ is an ordinary point or a regular singularity of $Y'=AY$). Then there is an integer
$c\ge0$, depending only on $q$, $i_0$, $A_0$, such that the following holds for every $N\ge0$, every
$P\in\C[z]^q$ with $\deg P_i\le N$, every $J\ge0$, all $Y_1,\dots,Y_J\in\mathcal S$ and
$\kappa_1,\dots,\kappa_J\in\R$ such that
\begin{itemize}\itemsep0pt
\item[(a)] the functions $R(Y_1),\dots,R(Y_J)$ on $\Dc$ are linearly independent over $\C$, and
\item[(b)] $R(Y_j)\in\mathrm{Nil}(\kappa_j)$ for every $j$,
\end{itemize}
and every $\tau\in\Z$ with
\[
(N+1)(q-\varrho)-\tau\ \le\ \kappa_1+\dots+\kappa_J :
\]
\begin{itemize}\itemsep0pt
\item[(i)] $\tau\ge-c$;
\item[(ii)] if $0\le\tau\le N-c$, then for every $\alpha\in\C$, $\alpha\ne0$, the matrix
$\big(P_{k,i}(\alpha)\big)_{1\le i\le q,\ 1\le k<\tau+c}$ has rank at least $q-\varrho$.
\end{itemize}
\end{minipage}}

\medskip
\noindent For comparison, here is the theorem of Fischler and Rivoal, copied from
\cite[\S3.1]{FR} (arXiv:2312.12043v2). There $q\ge1$, $A\in M_q(\C(z))$, $n\ge0$, $P_1,\dots,P_q\in\C[z]$
with $\deg P_i\le n$, $R(Y)$ and $P_{k,i}$ are as in (C5), (C6), and $\varrho$ is ``the dimension of the
$\C$-vector space of solutions $Y$ such that $R(Y)(z)$ is identically zero''.

\begin{quote}\small
\textbf{Theorem A} \cite{FR}. \emph{There exists a positive constant $c_1$, which depends only on $A$,
with the following property. Let $(Y_j)_{j\in J}$ be a family of solutions of $Y'=AY$ such that the
functions $R(Y_j)$, $j\in J$, are $\C$-linearly independent and belong to the Nilsson class at $0$.
Assume that
\[
\sum_{j\in J}\ord_0(R(Y_j))\ \ge\ (n+1)(q-\varrho)-\tau
\]
for some $\tau\in\Z$. Then: $(i)$ We have $\tau\ge-c_1$. $(ii)$ If $0\le\tau\le n-c_1$ then for any
$\alpha\in\C^*$ which is not a singularity of the differential system $Y'=AY$, the matrix
$(P_{k,i}(\alpha))_{1\le i\le q,\,1\le k<\tau+c_1}\in M_{q,\tau+c_1-1}(\C)$ has rank at least $q-\varrho$.}
\end{quote}

\noindent\textbf{Claim.} \emph{Statement \emph{(A2)} follows from Theorem~A of \cite{FR}, with $\varrho$ as
in \emph{(D6)}, with $c$ any integer $\ge c_1$.} Here are all the differences between the
two statements, and why each of them is harmless.
\begin{enumerate}\itemsep2pt
\item[(D1)] \emph{The system.} (A2) concerns only $A=z^{-i_0}A_0$ with $A_0$ a matrix of
polynomials: a special case. The only finite singularity is $0$, so every $\alpha\ne0$ is ``not a
singularity''. The point $\infty$ is in general an \emph{irregular} singularity of these systems;
Theorem~A requires nothing at $\infty$, and it allows arbitrary complex exponents and powers of
$\log(z)$ at $0$. Both facts come from the generalized Fuchs relation of Bertrand and Beukers
\cite{BB}, on which the proof in \cite{FR2} rests.
\item[(D2)] \emph{Where the solutions live.} In (A2) the solutions are the branches on $\Dc$ (C4), and
their remainders are functions on $\Dc$; ``Nilsson class at $0$'' and $\ord_0$ refer to the expansion
in the sector $\Dc\cap\{|z|<r\}$ with the principal branches (C3). Linear independence of functions
on $\Dc$ is the same as linear independence of the corresponding germs. This is the reading of ``a
solution of $Y'=AY$ whose remainder belongs to the Nilsson class at $0$'' which we use; considering the
solutions as functions on the fixed domain $\Dc$ gives a precise meaning to the word ``solution'' in
Theorem~A.
\item[(D3)] \emph{Orders.} Theorem~A has $\sum_j\ord_0R(Y_j)$; (A2) has real numbers $\kappa_j$ with
$R(Y_j)\in\mathrm{Nil}(\kappa_j)$. By (a) no $R(Y_j)$ is identically zero, so
$\ord_0R(Y_j)\ge\kappa_j$ by (C3), and the hypothesis of (A2) implies the hypothesis of Theorem~A.
\item[(D4)] \emph{The number $\varrho$} is the dimension of the space of solutions with identically
zero remainder; under (H0) it coincides with the number $\varrho$ of Theorem~A, see (D6). In the Lean
text a solution is represented by its value at $z=1$: $\varrho$ is defined as the dimension of the
subspace of $\C^q$ formed by the values $Y(1)$ of the solutions $Y$ with $R(Y)\equiv0$ on $\Dc$. Since
$Y\mapsto Y(1)$ is an isomorphism $\mathcal S\to\C^q$ (C4), this is the same number.
\item[(D5)] \emph{The constant.} Replacing $c_1$ by a larger number $c$ weakens (i), restricts the
range of $\tau$ in (ii), and adds rows to the matrix in (ii), which cannot decrease its rank. So an
integer $c\ge c_1$ may be used.
\item[(D6)] \emph{The point $0$, and the definition of $\varrho$.} We read $\varrho$ in Theorem~A as
the dimension of the space of the solutions $Y$ which are in the Nilsson class at $0$ and satisfy
$R(Y)\equiv0$, as in the original source \cite[\S5.1]{FR2}, where the solutions with zero remainder
are in the Nilsson class at the points of $\Sigma$ (here $\Sigma=\{0\}$). (A2) assumes (H0), that
is, $0$ is at worst a regular singularity; then every solution is in the Nilsson class at $0$, so
$\varrho$ is also the dimension of the space of all solutions with zero remainder, and (A2) follows
from Theorem~A. (H0) holds in our application (\S\ref{app:A1},
Step~5).
\item[(D7)] \emph{The rows in the Lean text.} In Lean the matrix in (ii) has the rows
$P^{[k]}(\alpha)$, $0\le k<\tau+c-1$, where $P^{[0]}=P$ and
$P^{[k+1]}=z^{i_0}(P^{[k]})'-k\,i_0\,z^{i_0-1}P^{[k]}+\tr A_0P^{[k]}$. One checks by induction that
$P^{[k]}=z^{ki_0}\,(P_{k+1,i})_i$. So the row number $k$ of the Lean matrix is $\alpha^{ki_0}\ne0$ times
the row number $k+1$ of the matrix of (ii), and $0\le k<\tau+c-1$ is $1\le k+1<\tau+c$: the two matrices
have the same rank.
\item[(D8)] \emph{Degenerate cases.} The Lean text also allows $q=0$ and $J=0$. For $q=0$ everything
is trivially true. For $J=0$ the hypothesis reads $(N+1)(q-\varrho)\le\tau$, so $\tau\ge0$, and in
(ii) $\tau\le N$ forces $q=\varrho$: also trivially true. The proof uses (A2) only with $q\ge1$, $J\ge1$.
\end{enumerate}

\noindent\textbf{How (A2) is used.} Twice in the proof of Proposition~\ref{prop:zero}, for one system
(the system \eqref{eq:quo} of rank $r$, with matrix in $M_r(\Q[z])$, regular at $0$, all of whose
solutions on $\Dc$ are polynomials in $z$ and in the entries of the matrix $\phi$ of (A1)): once
part (i) with $\tau=-c-1$, to obtain a contradiction; once part (ii) at $\alpha=1$.

\subsection{The statement (A1), and where it comes from}\label{app:A1}

\noindent\fbox{\begin{minipage}{0.97\textwidth}
\textbf{Statement (A1).} Let $n\ge0$ and let $g_1,\dots,g_n$ be $E$-functions \emph{(C2)} such that
$1,g_1(1),\dots,g_n(1)$ are linearly independent over $\Q$. Then there are an integer $m\ge0$, series
$f_0,\dots,f_m\in\Q[[z]]$, an integer $i_0\ge0$, a matrix $S_0\in M_{m+1}(\Q[z])$, rational numbers
$c_{i,\ell}$ $(1\le i\le n,\ 0\le \ell\le m)$, and a map $\phi:\Dc\to M_{m+1}(\C)$ such that:
\begin{itemize}\itemsep0pt
\item[(1)] every $f_{\ell}$ is an $E$-function;
\item[(2)] $z^{i_0}f_{\ell}'=\sum_{j=0}^m(S_0)_{\ell,j}f_j$ for $0\le \ell\le m$ (identities in $\Q[[z]]$);
\item[(3)] $g_i(1)=\sum_{\ell=0}^mc_{i,\ell}f_{\ell}(1)$ for $1\le i\le n$;
\item[(4)] $\phi$ is holomorphic on $\Dc$, $\phi(1)=I$, and $\phi'(z)=-\phi(z)\,z^{-i_0}S_0(z)$ on $\Dc$;
\item[(5)] every entry of $\phi$ is in $\mathrm{Nil}(\kappa)$ for some $\kappa$ \emph{(C3)};
\item[(6)] $f_0=1$, and $\sum_{\ell}p_{\ell}f_{\ell}=0$ with $p_{\ell}\in\C[z]$ implies $p_0=\dots=p_m=0$.
\end{itemize}
\end{minipage}}

\medskip
\noindent Item (6) is part of the hypothesis as it is written in Lean, but the verified proof never
uses it (Remark~\ref{rem:A1}); only (1)--(5) matter.

\smallskip\noindent\textbf{Derivation} (for $n\ge1$; for $n=0$ take $m=0$, $f_0=1$, $S_0=0$, $\phi=1$).
\begin{itemize}\itemsep2pt
\item[Step 1.] \emph{$1,g_1,\dots,g_n$ are linearly independent over $\C(z)$.} A relation over $\C(z)$
between power series with rational coefficients gives one over $\Q(z)$; clear denominators and
common factors, so that $\sum_ir_ig_i=r_0$ with coprime $r_i\in\Q[z]$; at $z=1$ the hypothesis gives
$r_i(1)=0$ for all $i$, a contradiction.
\item[Step 2.] Let $\mathcal V$ be the $\Q(z)$-vector space spanned by $1$ and all the derivatives
$g_i^{(k)}$ (finite dimensional by (E1), stable under $d/dz$). Choose a basis
$w=\tr(1,g_1,\dots,g_n,w_{n+1},\dots,w_m)$ of $\mathcal V$ in which the $w_j$ are derivatives of the
$g_i$. Then $w'=S_1w$ with $S_1\in M_{m+1}(\Q(z))$; the $w_j$ are $E$-functions, and
$1,w_1,\dots,w_m$ are linearly independent over $\C(z)$ (as in Step~1).
\item[Step 3.] \emph{$0$ is an ordinary point or a regular singularity of $Y'=S_1Y$.} By Andr\'e's
theorem \cite{An} (used in the same way in the proof of \cite[Proposition~1]{FR}), $0$ is at worst a
regular singularity of the minimal operator $L_i\in\Q(z)[d/dz]$ of $g_i$. The differential module
attached to $w'=S_1w$ is generated by the classes of $1,g_1,\dots,g_n$, hence is a quotient of the
direct sum of the modules $\C(z)[\partial]/\C(z)[\partial]L_i$ and $\C(z)[\partial]/\C(z)[\partial]\partial$;
and regular singularity passes to direct sums and quotients \cite[\S3.1]{PS}.
\item[Step 4.] Apply \cite[Proposition~2]{FR} (the desingularization lemma of Beukers, in the form
which preserves the function $1$ and the regular singularity at $0$), with $\mathbb K=\Q$, to the
$E$-functions $w_1,\dots,w_m$ and the system $w'=S_1w$. It gives $E$-functions $f_1,\dots,f_m\in\Q[[z]]$
such that, with $f_0=1$: $1,f_1,\dots,f_m$ are linearly independent over $\C(z)$;
$w_j=\sum_{\ell}Q_{j,\ell}f_{\ell}$ with $Q_{j,\ell}\in\Q[z]$; $f'=\widetilde Sf$ with $\widetilde S\in M_{m+1}(\Q[z,1/z])$;
and $0$ is at worst a regular singularity of $Y'=\widetilde SY$. Put $c_{i,\ell}=Q_{i,\ell}(1)$, choose $i_0$
with $S_0:=z^{i_0}\widetilde S\in M_{m+1}(\Q[z])$. This gives (1), (2), (3), (6).
\item[Step 5.] Let $U$ be the fundamental matrix of $Y'=\widetilde SY$ on $\Dc$ with $U(1)=I$, and
$\phi=U^{-1}$. Then $\phi'=-\phi\,\widetilde S$, which is (4). Since $0$ is at worst a regular
singularity, the entries of $U$ are in the Nilsson class at $0$; $\tr\phi$ is a fundamental matrix of
the dual system $Y'=-\tr\widetilde SY$, for which $0$ is also at worst a regular singularity, so the
entries of $\phi$ are in the Nilsson class at $0$ as well (the same fact is used in
\cite[\S4.5]{FR}, proof of Proposition~4(iv)). This is (5).
\end{itemize}

\noindent\textbf{How (A1) is used.} The proof works with the functions $z\mapsto\rho\,\phi(z)$,
$\rho\in(\C^{m+1})^n$, on $\Dc$; with the identity $\phi(z)f(z)=f(1)$ on $\Dc$, which follows from (2)
and (4); with the values $\phi(1)=I$; with (5) to know that everything is in the Nilsson class at $0$;
and with (1) for the arithmetic of the Taylor coefficients of the $f_{\ell}$ (conditions (E2), (E3) only).

\subsection{What is proved from (A1) and (A2)}\label{app:thm}
\noindent\fbox{\begin{minipage}{0.97\textwidth}
\textbf{Theorem.} Assume \emph{(A1)} and \emph{(A2)}. Let $n\ge0$ and let $g_1,\dots,g_n$ be
$E$-functions \emph{(C2)} such that $1,g_1(1),\dots,g_n(1)$ are linearly independent over $\Q$. Then
for every $\varepsilon>0$ there is $c>0$ such that for all $h=(h_0,\dots,h_n)\in\Z^{n+1}$, $h\ne0$,
\[
\big|h_0+h_1g_1(1)+\dots+h_ng_n(1)\big|\ \ge\ c\cdot\max\big(1,|h_0|,\dots,|h_n|\big)^{-n-\varepsilon}.
\]
\end{minipage}}

\medskip
\noindent Here $g(1)=\sum_{k\ge 0}a_k/k!$, and ``linearly independent over $\Q$'' is stated with integer
coefficients: $h_0+\sum_ih_ig_i(1)=0$ with $h\in\Z^{n+1}$ implies $h=0$.

\smallskip
\noindent From the same two statements, and with no further assumption, the formalization also
deduces Theorem~\ref{thm:dep}, Proposition~\ref{prop:root} and Corollary~\ref{cor:P1} of
\S\ref{sec:statements}; their statements as printed by Lean are in \S\ref{sec:lean}.

\subsection{Dictionary with the Lean text of \S\ref{sec:lean}}\label{app:dict}
{\small
\begin{longtable}{p{4.4cm}p{10.4cm}}
\hline
Lean & this appendix \\
\hline
\lean{Disc} & $\Dc$ (C1) \\
\lean{IsEFunction g}, \lean{ecoeff g N} & $g$ is an $E$-function (C2); $a_N=N!\,[z^N]g$ \\
\lean{val1 g} & $g(1)$ (the sum of the coefficients of the series) \\
\lean{NilssonGE u κ} & $u\in\mathrm{Nil}(\kappa)$ (C3) \\
\lean{sysMatrix A0 i0 z} & $A(z)=z^{-i_0}A_0(z)$ \\
\lean{SolvesOn A0 i0 Y} & $Y\in\mathcal S$ (C4); in Lean $Y$ is a function $\C\to\C^q$ of which only
the restriction to $\Dc$ matters: its coordinates are complex differentiable at every point of $\Dc$,
with $Y'=AY$ there \\
\lean{RegularAtZero A0 i0} & (H0) \\
\lean{remainder P Y} & $R(Y)$ (C5) \\
\lean{rho A0 i0 P} & $\varrho$ (D4) \\
\lean{rankAt A0 i0 P α K0} & the rank of the matrix with the rows $P^{[k]}(\alpha)$, $0\le k<K_0$ (D7) \\
\lean{(τ + c1 - 1).toNat} & $\max(\tau+c_1-1,0)$, the number of rows \\
\lean{MultiplicityInput} & Statement (A2), for all $q\ge0$ \\
\lean{SystemInput} & Statement (A1); items in the order (6a) $f_0=1$, (1), (6b), (2), (3), (4), (5) \\
\lean{ValuesIndependent g}, \lean{height h}, \lean{Measure n} & the hypothesis, $\max(1,|h_0|,\dots,|h_n|)$ (that is, $H$ for $h\ne0$),
and the conclusion of the Theorem of \S\ref{app:thm} \\
\hline
\end{longtable}}

\subsection{What has to be trusted}\label{app:list}
The formal proof deduces the Theorem of \S\ref{app:thm} from (A1) and (A2). Besides the statements
printed by Lean in \S\ref{sec:lean}, what has to be trusted is therefore:
\begin{enumerate}\itemsep2pt
\item that (A2) follows from \cite[Theorem~A]{FR}, with $\varrho$ as in (D6), by (D1)--(D8). The essential
points are the reading on the domain $\Dc$ (D2); that nothing is required at $\infty$ and that
arbitrary exponents and logarithms are allowed at $0$ (D1); the hypothesis (H0) (D6); and that the
constant $c_1$ depends on the system only, not on $N$, $P$, the family $(Y_j)$, $\tau$ or $\alpha$
(in the proof of Proposition~\ref{prop:zero} the system is fixed and $N$, $P$, the $Y_j$ and $\tau$
vary);
\item that (A1) follows from the literature by Steps 1--5 of \S\ref{app:A1}; in particular that
\cite[Proposition~2]{FR} applies to a vector made of $1$, several $E$-functions and derivatives of
them, and that the entries of the \emph{inverse} of the fundamental matrix are in the Nilsson class
at $0$;
\item that (C2) is the definition of an $E$-function in the strict sense, for rational coefficients,
and (C3) the Nilsson class with a lower bound for the generalized order.
\end{enumerate}

\noindent Gregory V. Chudnovsky, NYU Tandon, Brooklyn, New York, USA.

\medskip
 
\noindent St\'ephane Fischler, Universit\'e Paris-Saclay, CNRS, Laboratoire de math\'ematiques d'Orsay, 91405 Orsay, France.

\medskip

\noindent Tanguy Rivoal, Institut Fourier, Universit\'e Grenoble Alpes, CNRS, CS 40700, 38058 Grenoble cedex 9, France.

\bigskip

\noindent Keywords: $E$-functions, Irrationality Measures, Linear Independence Measures, Graded Pad\'e Approximants, Formal Verification, Lean~4

\bigskip

\noindent MSC 2020: 11J82 (primary); 11J72, 11J91, 68V20 (secondary)

\end{document}